\documentclass[leqno]{article}

\usepackage[english]{babel}

\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{tikz}
\usepackage{lmodern}
\usepackage{slashed}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true,hyperfootnotes=false]{hyperref}%

\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}

\usepackage{comment}

\usepackage{accents}

\newlength{\dhatheight}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}

\newcommand{\I}{\mathrm{I}} %
\newcommand{\M}{\mathrm{M}}
\newcommand{\diag}{\mathrm{diag}} %

\newcommand{\R}{\ensuremath{\mathbb{R}}}

\newcommand{\U}{\mathcal{U}}

\newcommand{\sgn}{\mathrm{sgn}}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}
\newcommand{\bnorm}[1]{ \big\| #1  \big\|}

\newcommand{\norm}[1]{\left\Vert#1\right\Vert}

\newcommand{\co}{\colon}

\newcommand{\ot}{\otimes}

\newcommand{\cb}{\mathrm{cb}}
\let\i\relax %
\newcommand{\i}{\mathrm{i}}

\newcommand{\ov}{\overset}

\newcommand{\epsi}{\varepsilon}
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}} %
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}}

\DeclareMathOperator{\Tr}{Tr} %
\let\ker\relax %
\DeclareMathOperator{\ker}{Ker} %
\DeclareMathOperator{\rank}{rank} %
\let\Re\relax %
\DeclareMathOperator{\Re}{Re} %

\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\newtheorem{quest}[thm]{Question}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}

\newtheorem{remark}[thm]{Remark}
\newtheorem{example}[thm]{Example}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}

\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}%

\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}

\newcommand\reallywidehat[1]{\arraycolsep=0pt\relax%
\begin{array}{c}
\stretchto{
  \scaleto{
    \scalerel*[\widthof{\ensuremath{#1}}]{\kern-.5pt\bigwedge\kern-.5pt}
    {\rule[-\textheight/2]{1ex}{\textheight}} %
  }{\textheight} %
}{0.5ex}\\           %
#1\\                 %
\rule{-1ex}{0ex}
\end{array}
}

\begin{document}
\selectlanguage{english}
\title{\bfseries{Large amplification levels for Schur multipliers\protect\\and Clifford dimension obstructions}}
\date{}
\author{\bfseries{C\'edric Arhancet and Adri\'an M. Gonz\'alez-P\'erez}}
\maketitle

\begin{abstract}
For each $1 < p < \infty$ with $p \neq 2$ and each even integer $r \geq 4$, we construct a one-parameter family of Schur symbols of size $2r(r-1)$ whose Schatten amplification norms increase strictly between levels $2^{\frac{r}{2}-1}-1$ and $2^{\frac{r}{2}-1}$ for every sufficiently small positive parameter. Consequently, no polynomial in the symbol size can be a universal exact stabilization bound. For $2 < p < \infty$, we characterize the norming matrices of the amplifications of every complex Hadamard Schur multiplier and obtain a variational formula for the first-order growth of a class of perturbations. A weighted CHSH inequality transfers the dimension obstruction for Clifford representations to this formula. We also construct real symmetric symbols with the same obstruction, bound the levels needed to attain the maximal first-order growth, and prove uniform finite-level approximation at fixed symbol size. For the smallest example, a tetrahedral configuration gives the exact derivative gap between levels one and two. A uniform bound on the completely bounded to bounded norm ratio describes a limitation of the construction. Concerning finite attainment of the completely bounded norm, we observe that the Schatten amplification norms coincide level by level with the matrix amplification norms, we describe classes of symbols for which the completely bounded norm is attained at a finite level, and we give a second-order criterion for a strict increase at the next level, which yields necessary conditions for attainment.
\end{abstract}

\makeatletter
\renewcommand{\@makefntext}[1]{#1}
\makeatother
\footnotetext{2020 {\it Mathematics subject classification:} 46L07, 47B10, 47L25, 81P45.\\
{\it Key words}: Schur multipliers, Schatten classes, completely bounded maps, amplification norms, Clifford algebras, CHSH inequalities.}
{\hypersetup{linkcolor=blue}\tableofcontents}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Introduction}
\label{sec:Introduction}

The completely bounded norm of a map between operator spaces is defined by a supremum over matrix amplifications. For maps into an operator-norm matrix algebra, Smith's lemma reduces this supremum to one finite level \cite{Smith1983}. For Schur multipliers on a Schatten class $S_n^p$, the corresponding amplification norms can be expressed on ordinary Schatten classes of increasing size. As a consequence of results of Pisier, these norms coincide at every level with the norms of the usual matrix amplifications, see Lemma~\ref{lem-levelwise}. The dependence of these norms on the ancillary dimension is the subject of this paper.

The distinction between boundedness and complete boundedness of Schur multipliers on $S^p$ is a longstanding problem, see \cite[Conjecture 8.1.12, p.~96]{Pisier1998} and \cite[Section 1]{CW2019}. Equality of the two norms for finite symbols is a stronger assertion than equality of the classes of bounded and completely bounded infinite multipliers. Caspers and Wildschut \cite[Section 5]{CW2019} discuss finite-dimensional approximation and numerical evidence concerning this distinction. More recently, Huang, Sukochev and Tomskova \cite[Theorem 1 and its proof]{HST2026} constructed $3 \times 4$ symbols for which the second Schatten amplification has larger norm than the multiplier itself, for every $1 < p < \infty$ with $p \neq 2$. Their proof perturbs a symbol at which all amplification norms coincide, and compares the right derivatives of the first two amplification norms. See also \cite{Arh2026} for an another example with a different approach. Finally, in \cite{HST2026b} a proof of the conjecture of Pisier is given.

Here we study a different feature: a strict increase at a prescribed large level. The level in our construction is exponential in the square root of the symbol size. In particular, neither the size of the symbol nor its square is a universal level at which the completely bounded norm is attained. The argument also excludes every polynomial universal exact bound. It leaves open whether a finite exact bound exists for each fixed symbol size and exponent.

The dimension obstruction comes from the CHSH$(r)$ XOR game associated with the complete graph. Slofstra \cite[Section 7.1]{Slofstra2011} describes its anticommutation relations, and Ostrev \cite[Theorem 5]{Ostrev2015} gives the structure of optimal strategies. These results use Clifford representations of dimension $2^{\frac{r}{2}}$ when $r$ is even. We prove a weighted version of the relevant inequality and show how its equality case occurs in a derivative of a Schur multiplier norm. Thus the Bell-game dimension obstruction is used to distinguish finite Schatten amplification levels.

All Schatten norms use the unnormalized trace. For $A \in \M_n(\Cbb)$, let $M_A(x)  \ov{\mathrm{def}}{=}  A \circ x$, where $\circ$ denotes entrywise multiplication. Write $M_A^{(m)} \ov{\mathrm{def}}{=} M_A \ot \Id_{S_m^p}$ and put
\begin{equation}
\label{eq-nu}
\nu_{p,m}(A) 
\ov{\mathrm{def}}{=} \norm{M_A \ot \Id_{S_m^p}}_{S_{nm}^p \to S_{nm}^p},
\quad
\nu_{p,\infty}(A) \ov{\mathrm{def}}{=} \sup_{m \geq 1}\nu_{p,m}(A).
\end{equation}
The identification here is the flat Schatten norm on $\Cbb^n \ot \Cbb^m$. By noncommutative Fubini and the amplification characterization of complete boundedness, $\nu_{p,\infty}(A) = \norm{M_A}_{\cb}$ for the canonical operator space structure on $S_n^p$, see \cite[Lemma 1.7, p.~23, and Theorem 1.9, p.~25]{Pisier1998}. Tensor flip shows that the order of the two tensor factors in \eqref{eq-nu} does not affect the norm. Zero-padding the ancillary factor shows that $m \mapsto \nu_{p,m}(A)$ is nondecreasing.

We now describe the family in our main result. Fix an even integer $r \geq 4$ and set $k = r(r-1)$, $n = 2k$, and $m_* = 2^{\frac{r}{2}-1}$. Enumerate the set
$\mathcal I_r \ov{\mathrm{def}}{=} \{(i,j,\theta) : 1 \leq i < j \leq r,\ \theta \in \{+1,-1\}\}$
in lexicographic order in $(i,j)$, placing $+1$ before $-1$. This identifies $\mathcal I_r$ with $\{1,\ldots,k\}$. Define $C = [c_{ab}] \in \M_k(\R)$ by
\begin{equation}
\label{eq-C}
c_{a,b} 
\ov{\mathrm{def}}{=} \delta_{a,i} + \theta\delta_{a,j}
\quad\text{when } b \leftrightarrow (i,j,\theta).
\end{equation}
Thus only the first $r$ rows of $C$ can be nonzero. Let $\omega = \exp(\frac{2\pi\mathrm{i}}{k})$ and $h_{ab} = \omega^{(a-1)(b-1)}$. Index the rows and columns of an $n \times n$ matrix by $(a,x)$ and $(b,y)$, where $1 \leq a,b \leq k$ and $x,y \in \{+1,-1\}$, in this order. For $t \in \R$, define
\begin{equation}
\label{eq-symbol}
A^{(r)}(t)_{(a,x),(b,y)} 
\ov{\mathrm{def}}{=} h_{ab}(1+t c_{ab}xy).
\end{equation}
Equivalently, with $H_k = (h_{ab})$, $J_2$ the all-ones matrix, and $R_2 = \begin{bmatrix}1&-1\\-1&1\end{bmatrix}$, this is
$A^{(r)}(t) = H_k \ot J_2 + t(H_k \circ C) \ot R_2$.

\begin{thm}
\label{thm-main}
Let $1 < p < \infty$ with $p \neq 2$, and let $r \geq 4$ be even. For the family \eqref{eq-symbol}, there exists $t_0(p,r) > 0$ such that
\begin{equation}
\label{eq-jump}
\nu_{p,m_*}\bigl(A^{(r)}(t)\bigr) > \nu_{p,m_*-1}\bigl(A^{(r)}(t)\bigr),
\quad 0 < t < t_0(p,r),
\quad m_*  \ov{\mathrm{def}}{=}  2^{\frac{r}{2}-1}.
\end{equation}
\end{thm}

The theorem gives a strict increase between two consecutive levels. It does not assert that the completely bounded norm is attained at $m_*$. The coefficients in \eqref{eq-symbol} are explicit, whereas the positive threshold $t_0(p,r)$ is obtained by compactness.

\begin{cor}
\label{cor-sizes}
For every $1 < p < \infty$ with $p \neq 2$, there are matrices $A \in \M_{924}(\Cbb)$ such that $\norm{M_A}_{\cb} > \nu_{p,924}(A)$. There are also matrices $A \in \M_{5304}(\Cbb)$ such that $\norm{M_A}_{\cb} > \nu_{p,5304^2}(A)$.

More generally, if an exact universal stabilization level $N(n,p)$ exists, in the sense that $\nu_{p,\infty}(A) = \nu_{p,N(n,p)}(A)$ for every $A \in \M_n(\Cbb)$, it necessarily satisfies
\begin{equation}
\label{eq-large-N}
N\bigl(2r(r-1),p\bigr) 
\geq 2^{\frac{r}{2}-1}
\quad\text{for every even }r \geq 4.
\end{equation}
In particular, no polynomial function of $n$ is an exact universal stabilization bound for fixed $p$ in this range.
\end{cor}

\begin{proof}
For $r = 22$, the parameters are $n = 924$ and $m_* = 1024$. Monotonicity gives $\nu_{p,\infty}(A) \geq \nu_{p,1024}(A) > \nu_{p,1023}(A) \geq \nu_{p,924}(A)$ for sufficiently small positive $t$.
For $r = 52$, they are $n = 5304$ and $m_* = 33554432$, while $5304^2 = 28132416 < m_*$. The same argument applies. If $N(2r(r-1),p) < m_*$, monotonicity and \eqref{eq-jump} contradict its defining property. Finally, $2^{\frac{r}{2}-1}$ grows faster than any fixed power of $2r(r-1)$.
\end{proof}

\paragraph{Approach of the paper}
At the unperturbed symbol $H_k \ot J_2$, every amplification has the same norm. We first describe all its norming matrices, allowing arbitrary rank. Their polar data produce a positive matrix $T$ and selfadjoint contractions $P_a,Q_b$. The derivative of the logarithmic norm is a weighted bilinear expression in these contractions. For the coefficient matrix $C$ in \eqref{eq-C}, this expression is the sum of CHSH expressions over all pairs. Equality forces pairwise anticommuting selfadjoint unitaries. The support dimension is at most twice the ancillary dimension, which yields the stated obstruction. Compactness is used on the original norming matrices to obtain a strict derivative gap, including limits in which the auxiliary positive matrix loses rank.

The norming-matrix calculation applies to every complex Hadamard matrix. This gives both a variational formula for arbitrary real perturbation coefficients and a construction with real symbols. The usual vector and Clifford representation of XOR correlations also gives an upper bound on the amplification level needed to attain the largest derivative in this class of perturbations. This bound concerns derivatives at the base point, rather than exact stabilization at positive perturbation parameters. We also obtain partial results on finite attainment: the attainment level behaves well under direct sums and tensor products, several classes of symbols attain the completely bounded norm at the first level, and a second-order perturbation at an additional ancillary dimension gives necessary conditions for attainment. Finally, we prove that the completely bounded to bounded norm ratios of the family \eqref{eq-symbol} remain uniformly bounded, even when the parameter is not small.

\paragraph{Structure of the paper}
Section~\ref{sec-examples} gives the coefficient pattern and small examples. Section~\ref{sec:preliminaries} fixes the amplification conventions and discusses Smith's lemma. Sections~\ref{sec-normers} and \ref{sec-chsh} contain the equality-case arguments. Section~\ref{sec-derivatives} gives the perturbation formula and its vector upper bound. We prove Theorem~\ref{thm-main}, compute the exact derivative gap for $r = 4$, and obtain the real-symbol variant in Section~\ref{sec-main-proof}. Section~\ref{sec-limits} treats uniform approximation, finite attainment and norm ratios. The last section formulates questions left by these results.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The construction in small dimensions}
\label{sec-examples}

Each edge $\{i,j\}$ of the complete graph on $r$ vertices contributes two columns to $C$: the column $e_i+e_j$ and the column $e_i-e_j$. Thus there are $2\binom r2 = k$ columns. We extend these vectors from $\R^r$ to $\R^k$ by zero padding. Figure~\ref{fig-incidence} shows the correspondence between an edge and its four nonzero coefficients. The associated contribution to the bilinear expression is
\begin{equation}
\label{eq-single-edge}
\langle P_i,Q_{ij,+}\rangle_T+\langle P_j,Q_{ij,+}\rangle_T
+\langle P_i,Q_{ij,-}\rangle_T-\langle P_j,Q_{ij,-}\rangle_T.
\end{equation}
Here $P_i$ and $Q_{ij,\pm}$ are selfadjoint contractions and $\langle\cdot,\cdot\rangle_T$ is the weighted real inner product of Lemma~\ref{lem-weighted-inner}. They appear in the variational formula of Proposition~\ref{prop-variational}. It is a CHSH expression for each pair, with the same $P_i$ used on all edges incident to vertex $i$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\node at (1.2,2.9) {Pairs for $r = 4$};
\node[circle,draw,fill=white,inner sep=2.5pt] (v1) at (0,2.1) {$1$};
\node[circle,draw,fill=white,inner sep=2.5pt] (v2) at (2.4,2.1) {$2$};
\node[circle,draw,fill=white,inner sep=2.5pt] (v3) at (0,0) {$3$};
\node[circle,draw,fill=white,inner sep=2.5pt] (v4) at (2.4,0) {$4$};
\draw[very thick] (v1)--(v2);
\draw (v1)--(v3) (v1)--(v4) (v2)--(v3) (v2)--(v4) (v3)--(v4);
\node at (1.2,-0.65) {$6$ edges, $12$ columns};
\node at (7,2.9) {The two columns for $\{i,j\}$};
\node[circle,draw,fill=white,inner sep=2.5pt] (i) at (5.3,2.1) {$i$};
\node[circle,draw,fill=white,inner sep=2.5pt] (j) at (5.3,0) {$j$};
\node[draw,fill=white,inner sep=3pt] (plus) at (8.7,2.1) {$(i,j,+)$};
\node[draw,fill=white,inner sep=3pt] (minus) at (8.7,0) {$(i,j,-)$};
\draw (i)--node[above] {$+1$} (plus);
\draw (i)--node[pos=0.25,fill=white,inner sep=1pt] {$+1$} (minus);
\draw (j)--node[pos=0.25,fill=white,inner sep=1pt] {$+1$} (plus);
\draw[dashed] (j)--node[below] {$-1$} (minus);
\node at (7,-0.65) {$c_{a,(i,j,\theta)} = \delta_{a,i}+\theta\delta_{a,j}$};
\end{tikzpicture}
\caption{The coefficient pattern. Each of the six edges on the left gives a copy of the signed incidence pattern on the right. Only the two indicated rows of these columns are nonzero. Line crossings are not vertices. The dashed edge denotes a negative coefficient.}
\label{fig-incidence}
\end{figure}

\begin{example}\normalfont
\label{ex-r4-symbol}
Let $r = 4$. Then $k = 12$, $n = 24$ and $m_* = 2$. The successive pairs of columns are indexed by $(1,2)$, $(1,3)$, $(1,4)$, $(2,3)$, $(2,4)$ and $(3,4)$, with the plus column before the minus column. In this order, $C = \begin{bmatrix}C_0\\0_{8\times12}\end{bmatrix}$, where
\begingroup
\setcounter{MaxMatrixCols}{12}
\begin{equation}
\label{eq-r4-coefficients}
C_0 = \begin{bmatrix}
1&1&1&1&1&1&0&0&0&0&0&0\\
1&-1&0&0&0&0&1&1&1&1&0&0\\
0&0&1&-1&0&0&1&-1&0&0&1&1\\
0&0&0&0&1&-1&0&0&1&-1&1&-1
\end{bmatrix}.
\end{equation}
\endgroup
Put $\omega = \exp(\frac{2\pi\i}{12})$. The complete $24 \times24$ symbol is specified by its $2\times2$ blocks:
\begin{equation}
\label{eq-r4-blocks}
A^{(4)}(t)_{a,b}
= \omega^{(a-1)(b-1)}
\begin{bmatrix}1+tc_{ab}&1-tc_{ab}\\1-tc_{ab}&1+tc_{ab}
\end{bmatrix},
\quad 1 \leq a,b \leq 12.
\end{equation}
The signs in a block are determined by the products $xy$, with the plus index first in both rows and columns. For instance,
\[
A^{(4)}(t)_{1,1} 
= \begin{bmatrix}1+t&1-t\\1-t&1+t\end{bmatrix},
\quad
A^{(4)}(t)_{2,2} 
= \omega\begin{bmatrix}1-t&1+t\\1+t&1-t\end{bmatrix}.
\]
Every block in the last eight block rows is unchanged by the perturbation. Theorem~\ref{thm-main} separates levels $1$ and $2$ for sufficiently small positive $t$. Proposition~\ref{prop-r4-derivatives} below computes both logarithmic derivatives exactly. No particular positive value of $t$ is needed in this description.
\end{example}

\begin{example}\normalfont
For $r = 6$, there are $15$ pairs, $k = 30$ columns and a symbol of size $60$. The columns are again $e_i+e_j,e_i-e_j$ in lexicographic order, followed by zero padding of the rows to dimension $30$. Theorem~\ref{thm-main} now separates levels $3$ and $4$. More generally, the first parameters and the two larger instances of Corollary~\ref{cor-sizes} are
\[
\begin{array}{c|r|r|r}
r&k&n&m_*\\ \hline
4&12&24&2\\
6&30&60&4\\
8&56&112&8\\
22&462&924&1024\\
52&2652&5304&33554432
\end{array}
\]
The support dimension of an optimal Clifford realization is $2m_*$. This differs from the amplification level $m_*$, since each row and column index of the symbol has two sign components.
\end{example}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Preliminaries and amplification conventions}
\label{sec:preliminaries}

For $1 \leq p < \infty$, the norm on $S_n^p$ is $\norm{x}_p \ov{\mathrm{def}}{=} (\Tr|x|^p)^{\frac{1}{p}}$, where $\Tr$ is the unnormalized trace. We write $S_n^\infty = \M_n(\Cbb)$ with the operator norm. We use the operator space structure on $S_n^p$ of \cite[(1.3), p.~18]{Pisier1998}: the space $S_n^\infty = \M_n(\Cbb)$ carries its natural structure, the space $S_n^1$ is identified with the Haagerup tensor product of the row and column operator Hilbert spaces of dimension $n$, as in \cite[(1.1), p.~18]{Pisier1998}, and $S_n^p$ is the complex interpolation space $(S_n^\infty,S_n^1)_{\frac{1}{p}}$. For finite matrices, see also \cite[Remark, p.~19, and p.~25]{Pisier1998}. All tensor products of finite matrices below act on the indicated Hilbert-space tensor products.

For an operator space $E$, the spaces $\M_m(E)$ and $S_m^p[E]$ have different norms. Pisier's amplification characterization \cite[Lemma 1.7, p.~23]{Pisier1998} states, for any operator spaces $E,F$, any linear map $u \co E \to F$ and any $1 \leq p < \infty$, that
\begin{equation}
\label{eq-pisier-amplification}
\norm{u}_{\cb}
\ov{\mathrm{def}}{=} \sup_{m \geq 1}\norm{\Id_{\M_m} \ot u}_{\M_m(E) \to \M_m(F)}
= \sup_{m \geq 1}\norm{\Id_{S_m^p} \ot u}_{S_m^p[E] \to S_m^p[F]}.
\end{equation}
Noncommutative Fubini \cite[Theorem 1.9, p.~25]{Pisier1998} gives the complete isometry $S_m^p[S_n^p] = S_{mn}^p$. Combining it with \eqref{eq-pisier-amplification} and the tensor flip proves the completely bounded norm interpretation of \eqref{eq-nu}. These statements do not identify the norms of the spaces $\M_m(S_n^p)$ and $S_m^p[S_n^p]$. For example, for finite $p$,
\[
\norm{\I_m \ot e_{11}}_{\M_m(S_n^p)} 
= 1,
\quad
\norm{\I_m \ot e_{11}}_{S_m^p[S_n^p]} 
= m^{\frac{1}{p}}.
\]
The first equality follows from the matrix norm axioms, and the second from the unnormalized trace. However, the norms of the amplified maps coincide at every finite level. One inequality of the following identity is implicit in Pisier's deduction of the amplification characterization \eqref{eq-pisier-amplification} in \cite[Lemma 1.7, p.~23]{Pisier1998}, and the other one follows from \cite[Theorem 1.5, p.~21]{Pisier1998}. We include the short argument, since we use it at each fixed level.

\begin{lemma}
\label{lem-levelwise}
Let $E,F$ be operator spaces and let $u \co E \to F$ be a linear map. For any $1 \leq p < \infty$ and any integer $m \geq 1$, we have
\begin{equation}
\label{eq-levelwise}
\norm{\Id_{S_m^p} \ot u}_{S_m^p[E] \to S_m^p[F]}
= \norm{\Id_{\M_m} \ot u}_{\M_m(E) \to \M_m(F)}.
\end{equation}
In particular, for any $A \in \M_n(\Cbb)$ and any $m \geq 1$, we have
\[
\nu_{p,m}(A)
= \norm{\Id_{\M_m} \ot M_A}_{\M_m(S_n^p) \to \M_m(S_n^p)}.
\]
\end{lemma}

\begin{proof}
For $a,b \in \M_m$ and $y = [y_{ij}] \in \M_m(E)$, we put $a \cdot y \cdot b \ov{\mathrm{def}}{=} \bigl[\sum_{k,l=1}^m a_{ik}y_{kl}b_{lj}\bigr]_{i,j=1}^m$. Since $u$ is linear, we have $(\Id \ot u)(a \cdot y \cdot b) = a \cdot (\Id_{\M_m} \ot u)(y) \cdot b$. Recall that, by \cite[Theorem 1.5, p.~21]{Pisier1998}, the norm of an element $x$ of $S_m^p[E]$ is the infimum of $\norm{a}_{S_m^{2p}}\norm{y}_{\M_m(E)}\norm{b}_{S_m^{2p}}$ over all factorizations $x = a \cdot y \cdot b$ with $a,b \in \M_m$ and $y \in \M_m(E)$. Recall also that, by \cite[(1.7), p.~23]{Pisier1998}, for any $z \in \M_m(F)$ we have
\begin{equation}
\label{eq-pisier-sup}
\norm{z}_{\M_m(F)}
= \sup\left\{\norm{a \cdot z \cdot b}_{S_m^p[F]} : \norm{a}_{S_m^{2p}} \leq 1, \norm{b}_{S_m^{2p}} \leq 1\right\},
\end{equation}
and the same formula holds in $E$.

Let $x \in S_m^p[E]$ and let $x = a \cdot y \cdot b$ be a factorization as above. Applying the infimum formula in $F$ to the factorization $(\Id \ot u)(x) = a \cdot (\Id_{\M_m} \ot u)(y) \cdot b$, we obtain
\[
\norm{(\Id \ot u)(x)}_{S_m^p[F]}
\leq \norm{a}_{S_m^{2p}}\norm{\Id_{\M_m} \ot u}\norm{y}_{\M_m(E)}\norm{b}_{S_m^{2p}}.
\]
Taking the infimum over all factorizations of $x$ gives the inequality $\leq$ in \eqref{eq-levelwise}. Conversely, let $y \in \M_m(E)$. For any $a,b$ in the unit ball of $S_m^{2p}$, we have
\begin{align*}
\norm{a \cdot (\Id_{\M_m} \ot u)(y) \cdot b}_{S_m^p[F]}
&= \norm{(\Id \ot u)(a \cdot y \cdot b)}_{S_m^p[F]}
\leq \norm{\Id_{S_m^p} \ot u}\norm{a \cdot y \cdot b}_{S_m^p[E]} \\
&\ov{\eqref{eq-pisier-sup}}{\leq} \norm{\Id_{S_m^p} \ot u}\norm{y}_{\M_m(E)}.
\end{align*}
Taking the supremum over $a$ and $b$ and using \eqref{eq-pisier-sup} in $F$ gives the reverse inequality. For the last assertion, we take $E = F = S_n^p$ and $u = M_A$, and we use the complete isometry $S_m^p[S_n^p] = S_{mn}^p$ of \cite[Theorem 1.9, p.~25]{Pisier1998} together with the tensor flip, as above.
\end{proof}

Thus $\nu_{p,m}(A)$ is the norm of the $m$-th matrix amplification of $M_A \co S_n^p \to S_n^p$ in the usual sense. We nevertheless use the flat Schatten amplification \eqref{eq-nu} in all computations.

Let $p'$ be conjugate to $p$, with the usual endpoint convention. By \eqref{eq-nu}, $\nu_{p,m}(A)$ is the norm on $S_{nm}^p$ of the Schur multiplier $M_A \ot \Id_{S_m^p}$, whose symbol is $A \ot J_m$, where $J_m$ is the $m \times m$ matrix whose entries are all equal to one. For the sesquilinear duality $\langle x,y\rangle = \Tr(xy^*)$ between $S_{nm}^p$ and $S_{nm}^{p'}$, we have $\langle M_B(x),y\rangle = \sum_{i,j}b_{ij}x_{ij}\overline{y_{ij}} = \langle x,M_{\overline B}(y)\rangle$ for any symbol $B$, so the adjoint of $M_A \ot \Id_{S_m^p}$ is $M_{\overline A} \ot \Id_{S_m^{p'}}$. Moreover, entrywise conjugation is an antilinear isometry of $S_{nm}^{p'}$ which conjugates $M_{\overline A} \ot \Id_{S_m^{p'}}$ into $M_A \ot \Id_{S_m^{p'}}$. Consequently,
\begin{equation}
\label{eq-duality}
\nu_{p,m}(A) 
= \nu_{p',m}(\overline A) 
= \nu_{p',m}(A),
\quad m \geq 1.
\end{equation}
The same identity holds for the supremum over $m$.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Finite-level detection and Smith's lemma}

Smith's lemma states that a linear map $u \co E \to \M_N$ satisfies
\[
\norm{u}_{\cb} = \norm{\Id_{\M_N} \ot u }_{\M_N(E) \to \M_N(\M_N)},
\]
see \cite[Proposition 1.12, p.~26]{Pisier2003} and the original paper \cite{Smith1983}. Its target is the concrete operator-norm matrix space $\M_N$. The canonical operator space $S_N^p$ for finite $p$ is a different target. In particular, neither the factorization of $S_N^p$, for $1 < p < \infty$, as a Haagerup tensor product of an interpolated column space and an interpolated row space \cite[Theorem 1.1, p.~18, and p.~24]{Pisier1998}, nor the diagonal bimodule identity $M_A(d_1xd_2) = d_1M_A(x)d_2$ supplies the target hypothesis of Smith's lemma. Theorem~\ref{thm-main} gives a quantitative obstruction to replacing that hypothesis by a finite Schatten target, even for diagonal bimodule maps. By Lemma~\ref{lem-levelwise}, this obstruction concerns the matrix amplifications themselves: for $n = 924$, Corollary~\ref{cor-sizes} provides a linear map $u = M_A \co S_n^p \to S_n^p$ with $\norm{u}_{\cb} > \norm{\Id_{\M_n} \ot u}_{\M_n(S_n^p) \to \M_n(S_n^p)}$.

We distinguish four assertions. A strict increase at a given level concerns one inequality $\nu_{p,m}(A) > \nu_{p,m-1}(A)$. Finite attainment for an individual symbol asks for some $m = m(A,p)$ with $\nu_{p,m}(A) = \nu_{p,\infty}(A)$. Universal exact stabilization at fixed size asks for such an $m = N(n,p)$ independent of $A \in \M_n(\Cbb)$. Uniform approximation allows a relative error and a level depending also on that error. Monotonicity shows that equality with the supremum implies stabilization at every subsequent level. Equality at just two consecutive levels does not yield this implication by monotonicity alone. We obtain strict increases and uniform approximation, without asserting finite attainment.

At the exponents $1$, $2$ and $\infty$ below, no ancillary dimension is needed, see also \cite[p.~96]{Pisier1998}. We include the proof to specify the norm convention.

\begin{prop}
\label{prop-endpoints}
If $p \in \{1,2,\infty\}$, then $\nu_{p,m}(A) = \nu_{p,1}(A)$ for all $n,m \geq 1$ and $A \in \M_n(\Cbb)$.
\end{prop}

\begin{proof}
For $p = 2$, direct expansion of the Hilbert--Schmidt norm gives $\nu_{2,m}(A) = \max_{i,j}|a_{ij}|$.

For $p = \infty$, write $X = [X_{ij}]$ in $m \times m$ blocks. Let $\xi = (\xi_j)$ and $\eta = (\eta_i)$ be unit vectors in $(\Cbb^m)^n$. Choose unit vectors $v_j,u_i$ with $\xi_j = \norm{\xi_j}v_j$ and $\eta_i = \norm{\eta_i}u_i$, with arbitrary unit choices for zero coordinates. The maps $V e_j = e_j\ot v_j$ and $Ue_i = e_i\ot u_i$ are isometries. Let $z = U^*XV \in \M_n$, and let $\alpha_j = \norm{\xi_j}$ and $\beta_i = \norm{\eta_i}$. Then $\norm{z}_\infty \leq \norm{X}_\infty$, $\norm{\alpha}_2 = \norm{\beta}_2 = 1$, and
\[
\bigl|\langle (M_A\ot\Id)(X)\xi,\eta\rangle\bigr|
= \bigl|\langle M_A(z)\alpha,\beta\rangle\bigr|
\leq \nu_{\infty,1}(A)\norm{X}_\infty.
\]
Taking the supremum proves the upper bound, and the reverse bound follows by embedding a scalar corner. The case $p = 1$ follows from \eqref{eq-duality} and the case $p = \infty$.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Norming matrices for Hadamard multipliers}\label{sec-normers}

A complex Hadamard matrix of order $k$ is a matrix $H = (h_{ab})$ satisfying $|h_{ab}| = 1$ and $H^*H = k\I_k$. For $h \geq 1$, let $\mathcal F_{H,h}$ multiply the $(a,b)$ block of a matrix in $S_{kh}^p$ by $h_{ab}$. The Fourier matrix used in \eqref{eq-symbol} is one example. We need the complete equality case, including norming matrices of deficient rank.

\begin{lemma}
\label{lem-fourier-normers}
Let $2 < p < \infty$. Then $\norm{\mathcal F_{H,h}} = k^{\frac{1}{2}-\frac{1}{p}}$ for every $h \geq 1$. A nonzero matrix $X = [X_{ab}]$ attains this norm if and only if there exist an integer $1 \leq d \leq h$, a positive definite $S \in \M_d(\Cbb)$, and isometries $V_a,Z_b \co \Cbb^d \to \Cbb^h$ such that
\begin{equation}
\label{eq-normer-form}
X_{ab} = k^{-\frac{1}{2}}\overline{h_{ab}} V_a S Z_b^*.
\end{equation}
For such a matrix, if $Y = \mathcal F_{H,h}(X)$, then
\begin{equation}
\label{eq-normer-norms}
\norm{X}_p^p = k\Tr(S^p),
\quad \norm{Y}_p^p = k^{p/2}\Tr(S^p).
\end{equation}
\end{lemma}

\begin{proof}
Put $q = \frac{p}{2} > 1$. Write $X = [X_1\ \cdots\ X_k]$ in block columns, so $X_b \co \Cbb^h \to \Cbb^{kh}$, and let $C_b = X_bX_b^*$. Define $U_b = \bigoplus_{a=1}^k h_{ab}\I_h$. Then $Y$ has block columns $U_bX_b$, and
\begin{align}
\label{eq-base-chain}
\norm{Y}_p^2
&= \norm{\sum_b U_bC_bU_b^*}_q
\leq \sum_b\norm{C_b}_q \nonumber\\
&\leq k^{1-\frac{1}{q}}\left(\sum_b\norm{C_b}_q^q\right)^{\frac{1}{q}}
\leq k^{1-\frac{1}{q}}\norm{\sum_b C_b}_q
= k^{1-\frac{1}{q}}\norm{X}_p^2.
\end{align}
For completeness, the last inequality and its equality case can be proved by pinching. Let $R = [C_1^{\frac{1}{2}}\ \cdots\ C_k^{\frac{1}{2}}]$ and let $\mathcal E$ be block-diagonal pinching on its domain. Then $\mathcal E(R^*R) = \diag(C_1,\ldots,C_k)$, while $RR^* = \sum_b C_b$. Contractivity of pinching gives the last inequality. If equality holds, write $\mathcal E$ as the average of conjugations by the $k$ diagonal roots-of-unity unitaries. Strict convexity of $S^q$ implies that all conjugates of $R^*R$ are identical. Hence $R^*R$ is block diagonal, so $C_b^{\frac{1}{2}}C_c^{\frac{1}{2}} = 0$ for $b \neq c$. This is equivalent to $C_bC_c = 0$. The converse is immediate.

The upper bound in \eqref{eq-base-chain} is attained already by a scalar $\overline H$ corner: the singular values of $\overline H$ are all equal to $\sqrt{k}$, its image is the matrix $J_k$, whose only nonzero singular value is $k$, and the quotient is $k^{\frac{1}{2}-\frac{1}{p}}$.

Suppose now that $X$ is norming. Every inequality in \eqref{eq-base-chain} is an equality. Strict convexity of $S^q$ in the first triangle inequality makes all $U_bC_bU_b^*$ positively proportional. Equality in the scalar H\"older inequality makes their norms equal and nonzero. Consequently, there is one nonzero positive matrix $C$ such that $U_bC_bU_b^* = C$ for all $b$. The last equality also gives $C_bC_c = 0$ for $b \neq c$.

Write $C = \mathcal V S^2\mathcal V^*$ with $S$ positive definite on $\Cbb^d$ and $\mathcal V \co \Cbb^d \to \Cbb^{kh}$ an isometry. Orthogonality of the supports of the $C_b = U_b^*CU_b$ means that the ranges of $U_b^*\mathcal V$ are pairwise orthogonal. Write $\mathcal V_a \co \Cbb^d \to \Cbb^h$ for its row blocks and put $G_a = \mathcal V_a^*\mathcal V_a$. We have
\[
\sum_{a=1}^k h_{ab}\overline{h_{a1}}G_a = \delta_{b1}\I_d,
\quad 1 \leq b \leq k.
\]
The coefficient matrix in this linear system is invertible, since it is obtained from $H$ by multiplying its rows by nonzero scalars and transposing. Orthogonality of the columns of $H$ shows that $G_a = \frac{1}{k}\I_d$ is a solution. It is therefore the unique solution, entry by entry. Consequently, $V_a = \sqrt{k}\mathcal V_a$ is an isometry for every $a$, and $d \leq h$.

Since $X_bX_b^* = U_b^*\mathcal V S^2\mathcal V^*U_b$, the matrix $Z_b^* = S^{-1}\mathcal V^*U_bX_b$ satisfies $Z_b^*Z_b = \I_d$ and $X_b = U_b^*\mathcal V SZ_b^*$. Thus each $Z_b$ is an isometry, and taking row blocks gives \eqref{eq-normer-form}.

Conversely, start with \eqref{eq-normer-form} and put $\mathcal V = k^{-\frac{1}{2}}[V_1^*\ \cdots\ V_k^*]^*$. Orthogonality of the columns of $H$ gives $\mathcal V^*U_bU_c^*\mathcal V = \delta_{bc}\I_d$. Hence the ranges of $U_b^*\mathcal V$ are orthogonal, and $X_b = U_b^*\mathcal V SZ_b^*$ implies that the nonzero singular values of $X$ are those of $S$, repeated $k$ times. The output satisfies $Y = \mathcal V S\mathcal Z^*$ with $\mathcal Z = [Z_1^*\ \cdots\ Z_k^*]^*$ and $\mathcal Z^*\mathcal Z = k\I_d$. Its nonzero singular values are $\sqrt{k}$ times those of $S$. This proves \eqref{eq-normer-norms} and the converse.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{A weighted CHSH inequality}\label{sec-chsh}

The unweighted expression below is, up to normalization and, for \cite{Slofstra2011}, exchange of the two players, the CHSH$(r)$ expression of \cite[Section 7.1]{Slofstra2011} and \cite[Section 2.3 and Theorems 4 and 5]{Ostrev2015}. Differentiation in a Schatten norm introduces a positive weight that need not be scalar. We retain this weight in the equality argument, since the dimension obstruction must hold for every norming matrix.

\begin{lemma}
\label{lem-weighted-inner}
Let $p > 1$ and let $T \in \M_d(\Cbb)$ be positive definite with $\Tr(T^p) = 1$. On the real vector space of selfadjoint matrices define
\begin{equation}
\label{eq-inner}
\langle H,K\rangle_T 
= \Re\Tr(T^{p-1}H T K).
\end{equation}
This is a real inner product. Every selfadjoint contraction $H$ satisfies $\norm{H}_T \leq 1$. Moreover, $\norm{H}_T = 1$ if and only if $H^2 = \I_d$ and $HT = TH$.
\end{lemma}

\begin{proof}
Taking adjoints gives $\overline{\Tr(T^{p-1}HTK)} = \Tr(KTH T^{p-1}) = \Tr(T^{p-1}KTH)$ after cyclic permutation. Hence the real part is symmetric. In an eigenbasis $T = \diag(t_1,\ldots,t_d)$, all $t_i > 0$, and
\begin{align}
\label{eq-weight-bound}
\norm{H}_T^2
&= \frac12\sum_{i,j}(t_i^{p-1}t_j+t_j^{p-1}t_i)|H_{ij}|^2 \nonumber\\
&\leq \frac12\sum_{i,j}(t_i^p+t_j^p)|H_{ij}|^2
= \Tr(T^p H^2).
\end{align}
Indeed, the difference between the two scalar coefficients is
$(t_i-t_j)(t_i^{p-1}-t_j^{p-1}) \geq 0$.
The first expression is strictly positive when $H \neq 0$, so \eqref{eq-inner} is positive definite. If $H$ is a selfadjoint contraction, then $H^2 \leq \I_d$, and consequently $\Tr(T^pH^2) \leq 1$. Equality $\norm{H}_T = 1$ forces $\Tr(T^p(\I_d-H^2)) = 0$. Since $T^p$ is positive definite and $\I_d-H^2$ is positive, this implies $H^2 = \I_d$. Equality in the first inequality of \eqref{eq-weight-bound} also gives $H_{ij} = 0$ whenever $t_i \neq t_j$, since the scalar difference is then strictly positive. Thus $HT = TH$. Conversely, these two identities give $\norm{H}_T^2 = \Tr(T^p) = 1$.
\end{proof}

We use the Pauli matrices
$\sigma_x  \ov{\mathrm{def}}{=}  \begin{bmatrix}0&1\\1&0\end{bmatrix}$,
$\sigma_y  \ov{\mathrm{def}}{=}  \begin{bmatrix}0&-\mathrm{i}\\\mathrm{i}&0\end{bmatrix}$
and $\sigma_z  \ov{\mathrm{def}}{=}  \begin{bmatrix}1&0\\0&-1\end{bmatrix}$, and, for an integer $s \geq 1$, the Clifford matrices on $\Cbb^{2^s} = (\Cbb^2)^{\ot s}$ defined by
\begin{align}
\label{eq-gamma}
\Gamma_{2j-1} &\ov{\mathrm{def}}{=} \sigma_z^{\ot(j-1)} \ot \sigma_x\ot \I_2^{\ot(s-j)}, \nonumber\\
\Gamma_{2j} &\ov{\mathrm{def}}{=} \sigma_z^{\ot(j-1)} \ot \sigma_y\ot \I_2^{\ot(s-j)},
\quad 1 \leq j \leq s.
\end{align}
The Pauli matrices are traceless selfadjoint unitaries which anticommute pairwise. Hence each matrix \eqref{eq-gamma} is a selfadjoint unitary, as a tensor product of selfadjoint unitaries, and is traceless, since the trace is multiplicative on tensor products and one factor is $\sigma_x$ or $\sigma_y$. Two of these matrices which differ only in the $j$-th factor, namely $\Gamma_{2j-1}$ and $\Gamma_{2j}$, anticommute because $\sigma_x\sigma_y = -\sigma_y\sigma_x$. If $\Gamma_i$ has its factor $\sigma_x$ or $\sigma_y$ in the $j$-th position and $\Gamma_{i'}$ has it in the $j'$-th position with $j < j'$, then in the $j$-th position $\Gamma_{i'}$ has the factor $\sigma_z$, which anticommutes with $\sigma_x$ and $\sigma_y$, and in every other position the two factors commute. Thus the $2s$ matrices \eqref{eq-gamma} anticommute pairwise. The next lemma shows that the dimension $2^s$ is the smallest possible.

\begin{lemma}
\label{lem-clifford-dim}
Let $r = 2s$ be even. If selfadjoint unitaries $P_1,\ldots,P_r \in \M_d(\Cbb)$ satisfy $P_iP_j+P_jP_i = 0$ for $i \neq j$, then $2^s$ divides $d$.
\end{lemma}

\begin{proof}
The unitary $P_2$ exchanges the $+1$ and $-1$ eigenspaces of $P_1$. They therefore have equal dimension, and, after a unitary change of coordinates, $P_1 = \sigma_z \ot \I_h$ and $P_2 = \sigma_x \ot \I_h$, where $d = 2h$. To see the second assertion explicitly, write $P_2$ relative to the two eigenspaces of $P_1$. It has the form $\begin{bmatrix}0&U\\U^*&0\end{bmatrix}$ for a unitary $U$, which can be removed by a block-diagonal change of basis.

A selfadjoint matrix anticommuting with both $\sigma_z \ot \I_h$ and $\sigma_x \ot \I_h$ has the form $\sigma_y \ot R$, where $R$ is selfadjoint. Its being unitary is equivalent to $R^2 = \I_h$. Thus $P_3,\ldots,P_r$ yield $r-2$ pairwise anticommuting selfadjoint unitaries on $\Cbb^h$. Induction on $s$, starting with the already established evenness for $r = 2$, proves the divisibility.
\end{proof}

\begin{lemma}
\label{lem-CHSH}
Let $r \geq 2$, let $T$ be as in Lemma~\ref{lem-weighted-inner}, and let $P_i$ and $Q_{ij,+},Q_{ij,-}$ be selfadjoint contractions in $\M_d(\Cbb)$. Then
\begin{equation}
\label{eq-bell}
\mathcal B_T \ov{\mathrm{def}}{=} \sum_{i<j}\left(
\langle P_i+P_j,Q_{ij,+}\rangle_T+
\langle P_i-P_j,Q_{ij,-}\rangle_T\right)
\leq 2\sqrt2\binom r2.
\end{equation}
If equality holds, then all $P_i$ are selfadjoint unitaries and they anticommute pairwise. In particular, if $r$ is even, equality requires $d \geq 2^{\frac{r}{2}}$.
\end{lemma}

\begin{proof}
For each pair $i<j$, Cauchy--Schwarz, Lemma~\ref{lem-weighted-inner}, and the parallelogram identity give
\begin{align*}
\langle P_i+P_j,Q_{ij,+}\rangle_T+
\langle P_i-P_j,Q_{ij,-}\rangle_T
&\leq \norm{P_i+P_j}_T+\norm{P_i-P_j}_T\\
&\leq \sqrt{2\bigl(\norm{P_i+P_j}_T^2+\norm{P_i-P_j}_T^2\bigr)}\\
&= 2\sqrt{\norm{P_i}_T^2+\norm{P_j}_T^2}
\leq 2\sqrt2.
\end{align*}
This proves \eqref{eq-bell}. Equality in the sum requires equality for every pair. It forces $\norm{P_i}_T = \norm{P_j}_T = 1$, and equality in the middle scalar inequality forces $\norm{P_i+P_j}_T = \norm{P_i-P_j}_T = \sqrt2$. Equality in both Cauchy--Schwarz inequalities then gives
\begin{equation}
\label{eq-Q-equality}
\norm{Q_{ij,\pm}}_T = 1,
\quad Q_{ij,\pm} 
= \frac{P_i\pm P_j}{\sqrt2}.
\end{equation}
The faithfulness of the real inner product is important here: these are matrix identities, not merely identities modulo a seminorm. Lemma~\ref{lem-weighted-inner} implies $P_i^2 = P_j^2 = Q_{ij,\pm}^2 = \I_d$. Squaring \eqref{eq-Q-equality} yields $P_iP_j+P_jP_i = 0$. Lemma~\ref{lem-clifford-dim} finishes the proof.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{First-order norm growth}\label{sec-derivatives}
\label{sec-first}

\begin{lemma}
\label{lem-envelope}
Let $K$ be a compact metric space, and suppose that $g(t,x)$ is continuous near $\{0\}\times K$, is differentiable in $t$, and has continuous $t$ derivative there. Set $f(t)  \ov{\mathrm{def}}{=}  \max_{x \in K}g(t,x)$ and $K_0 = \{x \in K : g(0,x) = f(0)\}$. Then
\begin{equation}
\label{eq-envelope}
f'(0+) 
= \max_{x \in K_0}\partial_t g(0,x).
\end{equation}
\end{lemma}

\begin{proof}
The expansion $g(t,x) = g(0,x) + t\partial_tg(0,x) + o(t)$ is uniform in $x \in K$. Evaluating at a maximizer of $\partial_tg(0,\cdot)$ on $K_0$ gives the lower bound on the right derivative. For the upper bound choose maximizers $x_t$ of $g(t,\cdot)$. Every limit point as $t \downarrow 0$ belongs to $K_0$ by compactness and continuity. Since $g(0,x_t) \leq f(0)$, the same uniform expansion bounds the upper difference quotient by $\partial_tg(0,x_t)+o(1)$. Taking convergent subsequences proves the upper bound and the asserted derivative.
\end{proof}

Let $H$ be a complex Hadamard matrix of order $k$ and let $B = (b_{ab}) \in \M_k(\R)$. We consider
\begin{equation}
\label{eq-general-perturbation}
A_{H,B}(t) 
\ov{\mathrm{def}}{=} H \ot J_2 + t(H \circ B) \ot R_2.
\end{equation}
Fix $p > 2$ and $m \geq 1$, and abbreviate $A(t)  \ov{\mathrm{def}}{=}  A_{H,B}(t)$. Set
\begin{equation}
\label{eq-f}
f_m(t) = \log\nu_{p,m}(A(t)).
\end{equation}
The multiplier at $t = 0$ is $\mathcal F_{H,2m}$. Its coefficientwise invertibility ensures that $M_{A(0)}^{(m)}X \neq 0$ for every nonzero $X$. On the compact Schatten unit sphere, the function $\log\norm{M_{A(t)}^{(m)}X}_p$ and its derivative in $t$ are therefore continuous for $t$ in a neighborhood of zero. The standard differentiation formula is
\begin{equation}
\label{eq-log-derivative}
\left.\frac{\d}{\d t}\right|_{t=0}\log\norm{Y+tZ}_p
= \frac{\Re\Tr\bigl((Y|Y|^{p-2})^*Z\bigr)}{\norm{Y}_p^p}
\quad (Y \neq 0).
\end{equation}
It follows, for example, by differentiating $\Tr\bigl(((Y+tZ)^*(Y+tZ))^{\frac{p}{2}}\bigr)$ and using the trace derivative of $s \mapsto s^{\frac{p}{2}}$. The trace derivative identity for a continuously differentiable scalar function follows first for polynomials by cyclicity and then by uniform approximation of the scalar derivative on a compact interval. Since $\frac{p}{2} > 1$, the scalar derivative extends continuously to zero with value zero. The resulting matrix gradient $Y|Y|^{p-2}$ is continuous, including at rank-deficient $Y$. Thus singular nonzero matrices cause no difficulty. This same type of finite-dimensional envelope argument is used for Schur multiplier norm separation in \cite[proof of Lemma 2]{HST2026}.

\begin{lemma}
\label{lem-derivative-score}
Let $X$ be a nonzero norming matrix for $M_{A(0)}^{(m)}$. Then there are $d \leq 2m$, a positive definite matrix $T \in \M_d(\Cbb)$ with $\Tr(T^p) = 1$, and selfadjoint contractions $P_a,Q_b \in \M_d(\Cbb)$ such that
\begin{equation}
\label{eq-score-derivative}
\left.\frac{\d}{\d t}\right|_{t=0}\log\norm{M_{A(t)}^{(m)}X}_p
= \frac{1}{k^2}\sum_{a,b}b_{ab}\la P_a,Q_b\rangle_T.
\end{equation}
In addition, $\rank(\I_d \pm P_a) \leq m$ and $\rank(\I_d \pm Q_b) \leq m$ for all $a,b$. Conversely, every such tuple $(d,T,(P_a),(Q_b))$ is obtained from a unit norming matrix.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem-fourier-normers} with $h = 2m$. Split $V_a$ and $Z_b$ into two $m$-row blocks $V_{a,x}$ and $Z_{b,y}$, with $x,y \in \{+1,-1\}$. Define
$E_{a,x}  \ov{\mathrm{def}}{=}  V_{a,x}^*V_{a,x}$ and $F_{b,y}  \ov{\mathrm{def}}{=}  Z_{b,y}^*Z_{b,y}$.
These are positive matrices, each of rank at most $m$, and $E_{a,+}+E_{a,-} = F_{b,+}+F_{b,-} = \I_d$. Thus $P_a = E_{a,+}-E_{a,-}$ and $Q_b = F_{b,+}-F_{b,-}$ are selfadjoint contractions.

Let $Y = M_{A(0)}^{(m)}X$. Its $(a,x),(b,y)$ block is $Y_{(a,x),(b,y)} = k^{-\frac{1}{2}}V_{a,x}S Z_{b,y}^*$. Let $\dot Y$ denote the derivative of $M_{A(t)}^{(m)}X$ at zero. Its block is $b_{ab}xyY_{(a,x),(b,y)}$. Write $\mathcal V = k^{-\frac{1}{2}}[V_1^*\ \cdots\ V_k^*]^*$ and $\mathcal Z = [Z_1^*\ \cdots\ Z_k^*]^*$ for the stacked matrices. Then $\mathcal V$ is an isometry by the proof of Lemma~\ref{lem-fourier-normers}, $Y = \mathcal V S\mathcal Z^*$ and $\mathcal Z^*\mathcal Z = k\I_d$, so
\[
G \ov{\mathrm{def}}{=} Y|Y|^{p-2} = k^{(p-2)/2}\mathcal V S^{p-1}\mathcal Z^*,
\quad
G_{(a,x),(b,y)} = k^{(p-3)/2}V_{a,x}S^{p-1}Z_{b,y}^*.
\]
Consequently, the numerator in \eqref{eq-log-derivative} is
\[
k^{(p-4)/2}\sum_{a,b,x,y}b_{ab}xy\Re\Tr(S^{p-1}E_{a,x}S F_{b,y})
= k^{(p-4)/2}\sum_{a,b}b_{ab}\Re\Tr(S^{p-1}P_aS Q_b).
\]
The denominator satisfies $\norm{Y}_p^p \ov{\eqref{eq-normer-norms}}{=} k^{\frac{p}{2}}\Tr(S^p)$. Dividing and putting $T = \frac{S}{(\Tr(S^p))^{\frac{1}{p}}}$ gives \eqref{eq-score-derivative}. The rank assertions follow from the ranks of $E_{a,\pm}$ and $F_{b,\pm}$.

Conversely, suppose that the stated rank conditions hold. Factor the positive contractions $\frac{\I_d \pm P_a}{2}$ as $V_{a,\pm}^*V_{a,\pm}$ with $V_{a,\pm} \co \Cbb^d \to \Cbb^m$. Such factorizations exist precisely because the ranks are at most $m$. Stacking these two factors gives an isometry $V_a$. Construct $Z_b$ in the same way from $Q_b$. Put $S = k^{-\frac{1}{p}}T$ and define $X$ by \eqref{eq-normer-form}. Then \eqref{eq-normer-norms} gives $\norm{X}_p = 1$, and the calculation above yields the prescribed tuple and score.
\end{proof}

\begin{prop}
\label{prop-variational}
For $p > 2$ and $A_{H,B}(t)$ as in \eqref{eq-general-perturbation}, we have
\begin{equation}
\label{eq-variational}
f_m'(0+) 
= \frac{1}{k^2}\max \sum_{a,b=1}^k b_{ab} \la P_a,Q_b\ra_T,
\end{equation}
where the maximum is over $1 \leq d \leq 2m$, $T > 0$ with $\Tr(T^p) = 1$, and selfadjoint contractions $P_a,Q_b \in \M_d(\Cbb)$ satisfying
\begin{equation}
\label{eq-rank-constraints}
\rank(\I_d \pm P_a) \leq m, \quad \rank(\I_d \pm Q_b) \leq m.
\end{equation}
Although these parameters do not form a compact set, the maximum in \eqref{eq-variational} is attained.
\end{prop}

\begin{proof}
Apply Lemma~\ref{lem-envelope} on the Schatten unit sphere and use both directions of Lemma~\ref{lem-derivative-score}. The original set of unit norming matrices is compact, and the derivative in \eqref{eq-log-derivative} is continuous on it. This proves attainment. If a sequence of auxiliary positive matrices loses rank, its corresponding norming matrices still have a convergent subsequence on that sphere. Lemma~\ref{lem-fourier-normers} represents the limit with a positive definite matrix on its support, of possibly smaller dimension. Thus no lower bound on the eigenvalues of $T$ is needed.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{A vector upper bound and finite attainment of the derivative}
\label{sec-upper-bound}

For $B \in \M_k(\R)$, let
\begin{equation}
\label{eq-vector-value}
\beta(B) 
\ov{\mathrm{def}}{=} \max \left\{\sum_{a,b=1}^k b_{ab} \la u_a , v_b \ra :
u_a,v_b \in \R^{2k}, \norm{u_a}_2 = \norm{v_b}_2 = 1\right\}.
\end{equation}
This is the vector optimization associated with an XOR expression. The vector and Clifford descriptions are classical, see \cite[Theorem 2.5 and the subsequent discussion]{Slofstra2011}. The next proposition records their consequence for \eqref{eq-variational}.

\begin{prop}
\label{prop-derivative-attainment}
Put
\[
\kappa_k = \left\lfloor\frac{\sqrt{16k+1}-1}{2}\right\rfloor,
\quad L_k = 2^{\lceil \frac{\kappa_k}{2}\rceil-1}.
\]
For $p > 2$, the functions associated with \eqref{eq-general-perturbation} satisfy
\begin{equation}
\label{eq-vector-derivative}
f_m'(0+) \leq \frac{\beta(B)}{k^2},
\quad m \geq 1,
\quad \text{and} \quad
f_m'(0+) = \frac{\beta(B)}{k^2}, 
\quad m \geq L_k.
\end{equation}
\end{prop}

\begin{proof}
By Lemma~\ref{lem-weighted-inner}, the matrices $P_a,Q_b$, viewed as vectors in the real Hilbert space with inner product $\langle\cdot,\cdot\rangle_T$, have norms at most one. Append mutually orthogonal components, orthogonal also to their span, to make their norms one. This preserves every cross inner product. Their Gram matrix has size $2k$, so they can be represented in $\R^{2k}$. Proposition~\ref{prop-variational} gives the upper bound.

We choose a maximizer in \eqref{eq-vector-value} whose Gram matrix is an extreme point of the compact convex set
$\{G \in \M_{2k}(\R) : G \geq 0, G_{ii} = 1\}$.
This is possible since the objective is linear in $G$. Let $\kappa$ be its rank and write $G_{ij} = \la w_i , w_j \ra$, where the $w_i$ span $\R^\kappa$. If the matrices $w_iw_i^{\mathsf T}$ did not span the real symmetric $\kappa \times \kappa$ matrices, there would be a nonzero symmetric matrix $L$ with $\la Lw_i , w_i \ra = 0$ for every $i$. For sufficiently small $\eta > 0$, the positive matrices $\I_\kappa \pm \eta L$ would give two distinct Gram matrices with diagonal one and average $G$. They are distinct because the $w_i$ span $\R^\kappa$. This contradicts extremality. Thus $\frac{\kappa(\kappa+1)}{2} \leq 2k$, so $\kappa \leq \kappa_k$.

Set $s = \lceil \frac{\kappa}{2}\rceil$ and $d = 2^s$. The $2s$ Clifford matrices $\Gamma_1,\ldots,\Gamma_{2s}$ of \eqref{eq-gamma} on $\Cbb^d$ are traceless, pairwise anticommuting selfadjoint unitaries. For $u \in \R^\kappa$, put $\Gamma(u)  \ov{\mathrm{def}}{=}  \sum_{j=1}^\kappa u_j\Gamma_j$. For unit vectors $u,v$ we have
\[
\Gamma(u)^2 
= \I_d,\quad \Tr\Gamma(u) = 0,\quad
\frac{1}{d}\Tr\bigl(\Gamma(u)\Gamma(v)\bigr) 
= \la u,v\ra.
\]
Consequently, the two spectral projections of $\Gamma(u)$ have rank $\frac{d}{2}$. Take $P_a = \Gamma(u_a)$, $Q_b = \Gamma(v_b)$ and $T = d^{-\frac{1}{p}}\I_d$. The rank conditions \eqref{eq-rank-constraints} hold at $m = \frac{d}{2} \leq L_k$, and the score is $\beta(B)$. The converse in Lemma~\ref{lem-derivative-score} gives a unit norming matrix with this derivative. It remains admissible at every larger level by adding zero rows to the isometries. This proves \eqref{eq-vector-derivative}.
\end{proof}

\begin{remark}\normalfont
The proposition concerns the right derivatives of the finite-level norms. It does not identify the derivative of their supremum, since no interchange between this supremum and differentiation has been proved. It also does not imply exact stabilization of $\nu_{p,m}(A_{H,B}(t))$ for any $t > 0$. It shows that the first-order mechanism in this Hadamard class has an upper bound of the form $\exp(O(\sqrt{k}))$ on the required level.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Large amplification levels}\label{sec-main-proof}

\begin{proof}[of Theorem~\ref{thm-main}]
First suppose that $p > 2$, and take $H = H_k$ and $B = C$ in \eqref{eq-general-perturbation}. Lemmas~\ref{lem-envelope} and \ref{lem-derivative-score} express $f_m'(0+)$ as the maximum of the score \eqref{eq-score-derivative} over all norming matrices in the unit sphere. We write $Q_{ij,\theta} = Q_b$ when $b \leftrightarrow (i,j,\theta)$ as in \eqref{eq-C}. Since $\sum_a c_{ab}P_a = P_i+\theta P_j$ for such $b$, the sum $\sum_{a,b}c_{ab}\langle P_a,Q_b\rangle_T$, which is $k^2$ times the right-hand side of \eqref{eq-score-derivative}, is the left-hand side $\mathcal B_T$ of \eqref{eq-bell}. Since $2\binom r2 = k$, Lemma~\ref{lem-CHSH} gives
\begin{equation}
\label{eq-deriv-upper}
f_m'(0+) \leq \frac{\sqrt2}{k}
\quad\text{for all }m \geq 1.
\end{equation}
If $m < m_*$, every such norming matrix has $d \leq 2m < 2^{\frac{r}{2}}$. Equality in \eqref{eq-deriv-upper} is therefore impossible by Lemma~\ref{lem-CHSH}. The maximum here is attained: the set of norming matrices in a fixed finite-dimensional unit sphere is compact, and the derivative in \eqref{eq-log-derivative} is continuous. It follows that
\begin{equation}
\label{eq-deriv-strict}
f_m'(0+) 
< \frac{\sqrt2}{k}
\quad\text{whenever }m < m_*.
\end{equation}
No uniform eigenvalue lower bound for the auxiliary $T$ is being assumed. Compactness is applied to the original norming matrices $X$, so a loss of rank in a limiting $S$ does not create a missing boundary case.

We next attain equality at $m_*$. Write $r = 2s$ and $d = 2^s = 2m_*$. On $\Cbb^d = (\Cbb^2)^{\ot s}$, we take the Clifford matrices $\Gamma_1,\ldots,\Gamma_r$ of \eqref{eq-gamma}. They are traceless selfadjoint unitaries and anticommute pairwise. Put $P_i  \ov{\mathrm{def}}{=}  \Gamma_i$ for $1 \leq i \leq r$, set $P_a = \Gamma_1$ for $r < a \leq k$, and put $Q_{ij,\pm}  \ov{\mathrm{def}}{=}  \frac{1}{\sqrt2}(\Gamma_i\pm\Gamma_j)$. Every $P_a$ and $Q_b$ is a traceless selfadjoint unitary, so each of its two spectral projections has rank $\frac{d}{2} = m_*$. Therefore there are unitaries $V_a,Z_b \co \Cbb^d \to \Cbb^{m_*}\oplus\Cbb^{m_*}$ satisfying
\[
V_{a,\pm}^*V_{a,\pm} 
= \frac{\I_d\pm P_a}{2},
\quad
Z_{b,\pm}^*Z_{b,\pm} 
= \frac{\I_d\pm Q_b}{2}.
\]
This can be realized by taking coordinates in orthonormal eigenbases, first the $+1$ eigenspace and then the $-1$ eigenspace.

Set $S  \ov{\mathrm{def}}{=}  (kd)^{-\frac{1}{p}} \I_d$ and define $X$ by \eqref{eq-normer-form}. Lemma~\ref{lem-fourier-normers} makes $X$ a unit norming matrix at level $m_*$. Its normalized auxiliary matrix is $T = d^{-\frac{1}{p}} \I_d$, and the weighted inner product is simply $\la H,K \ra_T = d^{-1} \Re \Tr(HK)$. Pairwise anticommutation gives $\Tr(\Gamma_i\Gamma_j) = 0$ for $i \neq j$, while $\Tr(\Gamma_i^2) = d$. Consequently every pair in \eqref{eq-bell} contributes $2\sqrt2$. This proves
\begin{equation}
\label{eq-deriv-attain}
f_{m_*}'(0+) 
= \frac{\sqrt2}{k}.
\end{equation}

All $f_m(0)$ equal $(\frac{1}{2}-\frac{1}{p}) \log k$. Applying \eqref{eq-deriv-strict} with $m = m_*-1$ and comparing with \eqref{eq-deriv-attain}, let $\delta  \ov{\mathrm{def}}{=}  \frac{\sqrt2}{k}-f_{m_*-1}'(0+) > 0$. Then
\[
f_{m_*}(t)-f_{m_*-1}(t) 
= \delta t+o_{t \downarrow 0}(t).
\]
This is positive for every sufficiently small positive $t$, which proves \eqref{eq-jump} for $p > 2$.

Finally, let $1 < p < 2$ and $p'  \ov{\mathrm{def}}{=}  \frac{p}{p-1} > 2$. By \eqref{eq-duality}, we have $\nu_{p,m}(A) = \nu_{p',m}(A)$ for every $m \geq 1$ and every symbol $A$. The same family therefore works for $p$ by the already proved result for $p'$.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{An exact computation for the first example}

The smallest case admits a more explicit comparison. At level one, the relevant observables act on a space of dimension at most two. Their traceless parts form a real space of dimension three, in which four mutually orthogonal vectors cannot occur. A regular tetrahedron gives the optimum instead.

\begin{prop}
\label{prop-r4-derivatives}
Let $1 < p < \infty$ with $p \neq 2$, and put $f_m(t)  \ov{\mathrm{def}}{=}  \log\nu_{p,m}(A^{(4)}(t))$. Then
\begin{equation}
\label{eq-r4-derivatives}
f_1'(0+) = \frac{\sqrt3(1+\sqrt2)}{36},
\quad f_2'(0+) = \frac{\sqrt2}{12}.
\end{equation}
Consequently,
\begin{equation}
\label{eq-r4-gap}
\log\frac{\nu_{p,2}(A^{(4)}(t))}{\nu_{p,1}(A^{(4)}(t))}
= \frac{3\sqrt2-\sqrt3(1+\sqrt2)}{36}t+o_{t \downarrow 0}(t).
\end{equation}
The coefficient of $t$ is positive and independent of $p$ in the stated range.
\end{prop}

\begin{proof}
We first suppose that $p > 2$. At level $m = 1$, Proposition~\ref{prop-variational} allows only $d = 1$ or $d = 2$. In dimension one the weight is $T = 1$ and the observables are real numbers in $[-1,1]$. Each pair contributes at most $|P_i+P_j|+|P_i-P_j| = 2\max\{|P_i|,|P_j|\} \leq 2$. The total is at most $12$.

Suppose now that $d = 2$. The rank conditions \eqref{eq-rank-constraints} force each observable to have eigenvalues $+1$ and $-1$. Indeed, $\rank(\I_2-P) \leq 1$ and $\rank(\I_2+P) \leq 1$ force both eigenvalues to occur. Hence all the observables belong to the three-dimensional real space of traceless selfadjoint matrices. By Lemma~\ref{lem-weighted-inner}, their norms in this space with inner product $\langle\cdot,\cdot\rangle_T$ are at most one.

We can therefore bound their score by the maximum over vectors in the unit ball of $\R^3$. Since the objective is linear in each vector separately, this maximum is attained with all vectors on the unit sphere. Optimizing the two vectors for each pair then reduces the upper bound to
\[
\max_{\norm{u_i}_2 = 1}\sum_{1 \leq i < j \leq 4}
\left(\sqrt{2+2 \la u_i, u_j \ra}+\sqrt{2-2\la u_i, u_j \ra}\right),
\quad u_i \in \R^3.
\]
Let $G = (\la u_i, u_j \ra)_{i,j=1}^4$. Since $\Tr G = 4$ and $\rank G \leq 3$, Cauchy--Schwarz applied to its eigenvalues gives
\begin{equation}
\label{eq-tetra-gram}
4+2\sum_{i<j} \la u_i, u_j \ra^2 
= \Tr(G^2) \geq \frac{16}{3}.
\end{equation}
The function $h(z) = 2\sqrt{1+\sqrt{1-z}}$ is concave and decreasing on $[0,1]$: the function $y \mapsto \sqrt{1+y}$ is concave and increasing on $[0,\infty)$, and $z \mapsto \sqrt{1-z}$ is concave and decreasing on $[0,1]$. Also
$\sqrt{2+2c}+\sqrt{2-2c} = h(c^2)$ for $-1 \leq c \leq 1$. Jensen's inequality yields
\begin{align*}
\sum_{i<j}h(\la u_i, u_j \ra^2)
&\leq 6h\left(\frac{1}{6}\sum_{i<j}\la u_i, u_j \ra^2\right)\\
&\ov{\eqref{eq-tetra-gram}}{\leq} 6h(\tfrac{1}{9})
= 4\sqrt3(1+\sqrt2).
\end{align*}

To attain this bound, take the four unit vectors
\begin{equation}
\label{eq-tetra-vectors}
u_1 = \frac{(1,1,1)}{\sqrt3},\quad
u_2 = \frac{(1,-1,-1)}{\sqrt3},\quad
u_3 = \frac{(-1,1,-1)}{\sqrt3},\quad
u_4 = \frac{(-1,-1,1)}{\sqrt3}.
\end{equation}
They satisfy $\la u_i, u_j \ra = -\frac{1}{3}$ for $i \neq j$ and form a regular tetrahedron, as represented in Figure~\ref{fig-tetrahedron}. For $w = (w_1,w_2,w_3) \in \R^3$, put $\Lambda(w) = w_1\sigma_x+w_2\sigma_y+w_3\sigma_z$. The Pauli relations give $\Lambda(w)^2 = \norm{w}_2^2 \I_2$ and $\frac12\Tr(\Lambda(w)\Lambda(w')) = \la w, w'\ra$ for any $w,w' \in \R^3$. Choose
\[
P_i 
= \Lambda(u_i),\quad
Q_{ij,\pm} = \Lambda\left(\frac{u_i\pm u_j}{\norm{u_i\pm u_j}_2}\right),
\quad T = 2^{-\frac{1}{p}}\I_2.
\]
Set the unused $P_a$ equal to $P_1$. All these observables are traceless selfadjoint unitaries, so their two spectral projections have rank one. Thus \eqref{eq-rank-constraints} holds at level one. Each pair contributes $\frac{2}{\sqrt3}+2\sqrt{\frac{2}{3}}$, and the total is $4\sqrt3(1+\sqrt2) > 12$. Dividing by $k^2 = 144$ in \eqref{eq-variational} proves the first equality in \eqref{eq-r4-derivatives}. The second follows from \eqref{eq-deriv-attain}. Duality \eqref{eq-duality} gives the same formulas for $1 < p < 2$.

Finally, all base norms are $12^{|\frac{1}{2}-\frac{1}{p}|}$. Subtraction of the right derivatives gives \eqref{eq-r4-gap}. Its coefficient is positive because $\sqrt3+\sqrt6 < 3\sqrt2$, as follows by squaring and using $\sqrt2 < \frac{3}{2}$. This proves the assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\coordinate (u1) at (0,2.2);
\coordinate (u2) at (-2,-0.8);
\coordinate (u3) at (2,-0.8);
\coordinate (u4) at (0,0.15);
\draw (u1)--(u2) (u1)--(u3) (u1)--(u4) (u2)--(u4) (u3)--(u4);
\draw[dashed] (u2)--(u3);
\fill (u1) circle (2pt) node[above] {$u_1$};
\fill (u2) circle (2pt) node[left] {$u_2$};
\fill (u3) circle (2pt) node[right] {$u_3$};
\fill (u4) circle (2pt) node[below] {$u_4$};
\node[align=left] at (5.2,1.2) {$\norm{u_i}_2 = 1$\\$\la u_i,u_j\ra = -\frac13\quad (i \neq j)$\\$\sum_{i=1}^4 u_i = 0$};
\end{tikzpicture}
\caption{A schematic projection of the regular tetrahedron \eqref{eq-tetra-vectors}. The dashed segment is the rear edge. Its Pauli observables attain the maximal first-order score at level one. Level two instead permits four orthogonal Clifford directions on $\Cbb^4$, and gives the larger score $12\sqrt2$. Angles in the projection do not represent the spatial angles.}
\label{fig-tetrahedron}
\end{figure}

\begin{example}\normalfont
\label{ex-r4-clifford}
Suppose that $p > 2$. The level-two realization can be written using
\[
\Gamma_1 = \sigma_x\ot \I_2,\quad
\Gamma_2 = \sigma_y\ot \I_2,\quad
\Gamma_3 = \sigma_z\ot\sigma_x,\quad
\Gamma_4 = \sigma_z\ot\sigma_y.
\]
For instance, $\Gamma_1\Gamma_3 = -\Gamma_3\Gamma_1$ follows from $\sigma_x\sigma_z = -\sigma_z\sigma_x$, and the same Pauli relations verify all six pairs. Each $\Gamma_i$ and $\frac{1}{\sqrt2}(\Gamma_i\pm\Gamma_j)$ is a traceless selfadjoint unitary with two eigenvalues of each sign. With $T = 4^{-\frac{1}{p}}\I_4$, the two terms of every pair are $\sqrt2$ and $\sqrt2$. The factor $S = 48^{-\frac{1}{p}}\I_4$ in \eqref{eq-normer-form} gives a unit norming matrix in $S_{48}^p$ at the base symbol. By contrast, the tetrahedral realization above has $S = 24^{-\frac{1}{p}}\I_2$ and gives a unit norming matrix in $S_{24}^p$. Formula~\eqref{eq-r4-gap} compares their optimized first-order growth, but does not give an explicit perturbation radius.
\end{example}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Real symbols}

\begin{cor}
\label{cor-real}
Let $r \geq 4$ be even, put $k  \ov{\mathrm{def}}{=}  r(r-1)$, and let $q$ be the smallest power of two with $q \geq k$. For any $1 < p < \infty$ with $p \neq 2$, there is an explicit real one-parameter family $A_{\R}^{(r)}(t) \in \M_{2q}(\R)$ satisfying
\[
\nu_{p,m_*}\bigl(A_{\R}^{(r)}(t)\bigr)
> \nu_{p,m_*-1}\bigl(A_{\R}^{(r)}(t)\bigr), 
\quad 0 < t < t_{\R}(p,r),
\]
for some $t_{\R}(p,r) > 0$, where $m_*  \ov{\mathrm{def}}{=}  2^{\frac{r}{2}-1}$. The symbol size satisfies $2q < 4r(r-1)$. There is also a real symmetric family of size $4q$ with the same amplification norms at every level.
\end{cor}

\begin{proof}
Let $\widetilde C \in \M_q(\R)$ be obtained from $C$ by zero padding and let $H_q  \ov{\mathrm{def}}{=}  \begin{bmatrix}1&1\\1&-1
\end{bmatrix}^{\ot \log_2 q}$. This is a real Hadamard matrix. Define
\[
A_{\R}^{(r)}(t) 
 \ov{\mathrm{def}}{=}  H_q \ot J_2 + t(H_q \circ \widetilde C) \ot R_2.
\]
For $p > 2$, Proposition~\ref{prop-variational} gives the same CHSH score, now divided by $q^2$. Hence the maximal derivative is $k\sqrt{2}/q^2$, it is attained at $m_*$, and it is strictly smaller below $m_*$. The unused rows and columns impose no additional restrictions: set their observables equal to $\Gamma_1$ in the construction above. All base norms are $q^{\frac{1}{2}-\frac{1}{p}}$, so the derivative gap proves the assertion. Apply \eqref{eq-duality} for $1 < p < 2$. Finally, $k \leq q < 2k$ by the choice of $q$.

For the last assertion, for any square symbol $A$ define
\[
\widehat A 
= \begin{bmatrix}
0&A\\ 
A^{\mathsf T}&0
\end{bmatrix}.
\]
Transposition of the full amplified matrices shows that $\nu_{p,m}(A^{\mathsf T}) = \nu_{p,m}(A)$. The projection onto the two off-diagonal blocks is contractive: it is $X \mapsto \frac{1}{2}(X-UXU)$, where $U = \diag(\I,-\I)$. On its range the Schatten $p$-norm is the $\ell^p$ sum of the two block norms. Consequently, $\nu_{p,m}(\widehat A) \leq \nu_{p,m}(A)$. Testing only the upper-right block gives the reverse inequality. Apply this identity to $A = A_{\R}^{(r)}(t)$, which makes $\widehat A$ real and symmetric.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Approximation, finite attainment and norm ratios}\label{sec-limits}
\begin{prop}
\label{prop-approx}
Fix $n \geq 1$, $1 \leq p \leq \infty$, and $0 < \epsi < 1$. There exists an integer $N = N(n,p,\epsi)$ such that for any $A \in \M_n(\Cbb)$, we have
\begin{equation}
\label{eq-approx}
(1-\epsi)\norm{M_A}_{\cb}
\leq \nu_{p,N}(A)
\leq \norm{M_A}_{\cb}.
\end{equation}
\end{prop}

\begin{proof}
For each coefficient, the corner map $X \mapsto (e_{ii}\ot \I_m)X(e_{jj}\ot \I_m)$ is contractive on the relevant Schatten class. Consequently $\nu_{p,\infty}(A) \leq \sum_{i,j}|a_{ij}|$, and
$|\nu_{p,m}(A)-\nu_{p,m}(B)| \leq \sum_{i,j}|a_{ij}-b_{ij}|$ uniformly in $m$, including $m = \infty$. Also $\nu_{p,\infty}(A) \geq \max_{i,j}|a_{ij}|$. Thus $K  \ov{\mathrm{def}}{=}  \{A : \nu_{p,\infty}(A) = 1\}$ is compact.

The sets $U_m = \{A \in K : \nu_{p,m}(A) > 1-\epsi\}$ are relatively open, are increasing in $m$, and cover $K$ by definition of the supremum. A finite subcover therefore reduces to one $U_N$. Homogeneity gives \eqref{eq-approx} for all $A$, with $A = 0$ immediate.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{Partial results on finite attainment}
\label{sec-attainment}

In this subsection, we fix $1 < p < \infty$. For any $A \in \M_n(\Cbb)$, we put
\begin{equation}
\label{eq-attainment-level}
m_p(A)
\ov{\mathrm{def}}{=} \min\bigl\{m \geq 1 : \nu_{p,m}(A) = \nu_{p,\infty}(A)\bigr\} \in \{1,2,\ldots\} \cup \{\infty\},
\end{equation}
with the convention $\min \emptyset = \infty$. By monotonicity, we have $\nu_{p,m}(A) = \nu_{p,\infty}(A)$ for any $m \geq m_p(A)$, and $m_p(A) \leq m$ if and only if $\nu_{p,m}(A) = \nu_{p,\infty}(A)$. Question~\ref{quest-attainment} asks whether $m_p(A) < \infty$ for any symbol $A$, and Theorem~\ref{thm-main} gives $m_p(A^{(r)}(t)) \geq m_*$ for $0 < t < t_0(p,r)$. By \eqref{eq-duality}, we have $m_p(A) = m_{p'}(A)$. For any $\lambda \in \Cbb \setminus \{0\}$, we have $m_p(\lambda A) = m_p(A)$, since every $\nu_{p,m}$ is homogeneous. We also use rectangular symbols $A \in \M_{n,k}(\Cbb)$, for which $\nu_{p,m}(A)$ is defined in the same way on $S^p(\Cbb^k \ot \Cbb^m,\Cbb^n \ot \Cbb^m)$. Padding a rectangular symbol with zero rows or columns does not change any $\nu_{p,m}$: the multiplier with the padded symbol is the composition of the compression to the corresponding corner, which is contractive, with the original multiplier, and the corner is isometrically embedded.

We first record an interpolation estimate, which is also used in the proof of Proposition~\ref{prop-ratio}.

\begin{lemma}
\label{lem-interpolation}
Let $2 < p < \infty$ and $A \in \M_{n,k}(\Cbb)$. For any $m \geq 1$, we have
\begin{equation}
\label{eq-interpolation}
\nu_{p,m}(A)
\leq \nu_{\infty,m}(A)^{1-\frac{2}{p}}\nu_{2,m}(A)^{\frac{2}{p}}
= \nu_{\infty,1}(A)^{1-\frac{2}{p}}\Bigl(\max_{i,j}|a_{ij}|\Bigr)^{\frac{2}{p}}.
\end{equation}
\end{lemma}

\begin{proof}
By \cite[Corollary 1.4, p.~19]{Pisier1998} applied with $E = \Cbb$, we have $S^p = (S^\infty,S^2)_\theta$ isometrically, with $\theta = \frac{2}{p}$. The same identity holds for the spaces of operators between the finite-dimensional spaces $\Cbb^k \ot \Cbb^m$ and $\Cbb^n \ot \Cbb^m$, viewed as corners of $S^\infty$ and $S^2$. Indeed, the inclusion of a corner and the compression onto that corner are contractive for both endpoint norms, so that the interpolation property \cite[p.~57]{Pisier2003} gives the two inequalities between the interpolated norm of the corner and the norm induced by $(S^\infty,S^2)_\theta$. The interpolation property applied to $M_A \ot \Id_{S_m^p}$ gives the inequality in \eqref{eq-interpolation}. The proof of Proposition~\ref{prop-endpoints} applies to rectangular symbols, with unit vectors $\xi \in (\Cbb^m)^k$ and $\eta \in (\Cbb^m)^n$ and with $z = U^*XV \in \M_{n,k}$, and gives $\nu_{\infty,m}(A) = \nu_{\infty,1}(A)$ and $\nu_{2,m}(A) = \max_{i,j}|a_{ij}|$.
\end{proof}

The class of symbols for which Question~\ref{quest-attainment} has a positive answer is stable under the following operations.

\begin{prop}
\label{prop-attainment-stability}
Let $A \in \M_{n_1}(\Cbb)$ and $B \in \M_{n_2}(\Cbb)$, and let $A \oplus B \in \M_{n_1+n_2}(\Cbb)$ denote the block diagonal symbol with zero off-diagonal blocks.
\begin{enumerate}
\item For any $m \geq 1$, we have $\nu_{p,m}(A \oplus B) = \max\{\nu_{p,m}(A),\nu_{p,m}(B)\}$. Consequently, $m_p(A \oplus B) \leq \max\{m_p(A),m_p(B)\}$.
\item For any $m_1,m_2 \geq 1$, we have $\nu_{p,m_1m_2}(A \ot B) \geq \nu_{p,m_1}(A)\nu_{p,m_2}(B)$, and $\nu_{p,\infty}(A \ot B) = \nu_{p,\infty}(A)\nu_{p,\infty}(B)$. Consequently, $m_p(A \ot B) \leq m_p(A)m_p(B)$.
\end{enumerate}
\end{prop}

\begin{proof}
1. Testing $M_{A \oplus B}^{(m)}$ on matrices supported in one of the two diagonal blocks gives the inequality $\geq$. Conversely, let $X$ be a matrix of size $(n_1+n_2)m$, written in two by two block form according to $\Cbb^{n_1} \oplus \Cbb^{n_2}$. The off-diagonal blocks of $M_{A \oplus B}^{(m)}(X)$ vanish, and its diagonal blocks are $M_A^{(m)}(X_{11})$ and $M_B^{(m)}(X_{22})$. Since the Schatten $p$-norm of a block diagonal matrix is the $\ell^p$ sum of the norms of its blocks, we obtain
\[
\bnorm{M_{A \oplus B}^{(m)}(X)}_p^p
\leq \max\{\nu_{p,m}(A),\nu_{p,m}(B)\}^p\bigl(\norm{X_{11}}_p^p+\norm{X_{22}}_p^p\bigr)
\leq \max\{\nu_{p,m}(A),\nu_{p,m}(B)\}^p\norm{X}_p^p,
\]
where in the last inequality we used the contractivity of the block diagonal pinching on $S^p$, written as the average of $X$ and of its conjugate by the unitary $\diag(\I,-\I)$. Now, suppose that the integer $M \ov{\mathrm{def}}{=} \max\{m_p(A),m_p(B)\}$ is finite. We deduce
\[
\nu_{p,M}(A \oplus B)
= \max\{\nu_{p,\infty}(A),\nu_{p,\infty}(B)\}
= \nu_{p,\infty}(A \oplus B).
\]

2. Let $X_1 \in \M_{n_1m_1}$ and $X_2 \in \M_{n_2m_2}$. Conjugation by the permutation unitary of $\Cbb^{n_1} \ot \Cbb^{m_1} \ot \Cbb^{n_2} \ot \Cbb^{m_2}$ onto $\Cbb^{n_1} \ot \Cbb^{n_2} \ot \Cbb^{m_1} \ot \Cbb^{m_2}$ preserves the Schatten norms and transforms $M_A^{(m_1)} \ot M_B^{(m_2)}$ into $M_{A \ot B}^{(m_1m_2)}$, since both maps multiply the entry with row index $(i,\alpha,k,\gamma)$ and column index $(j,\beta,l,\delta)$ by $a_{ij}b_{kl}$. The singular values of a tensor product are the products of the singular values of the factors. Consequently, we have
\[
\nu_{p,m_1m_2}(A \ot B)
\geq \frac{\norm{M_A^{(m_1)}(X_1)}_p\norm{M_B^{(m_2)}(X_2)}_p}{\norm{X_1}_p\norm{X_2}_p}
\]
for any nonzero $X_1,X_2$, which gives the first inequality. Taking the supremum over $m_1$ and $m_2$ gives $\nu_{p,\infty}(A \ot B) \geq \nu_{p,\infty}(A)\nu_{p,\infty}(B)$. Conversely, for any $m \geq 1$, the map $M_{A \ot B}^{(m)}$ acting on $S^p(\Cbb^{n_1} \ot \Cbb^{n_2} \ot \Cbb^m)$ is the composition of $M_A \ot \Id_{S^p_{n_2m}}$ with the map $\Id_{S_{n_1}^p} \ot M_B \ot \Id_{S_m^p}$. The latter is conjugate, by a permutation of the tensor factors, to $M_B \ot \Id_{S^p_{n_1m}}$. We deduce $\nu_{p,m}(A \ot B) \leq \nu_{p,n_2m}(A)\nu_{p,n_1m}(B) \leq \nu_{p,\infty}(A)\nu_{p,\infty}(B)$. Finally, if $m_p(A)$ and $m_p(B)$ are finite, then
\[
\nu_{p,m_p(A)m_p(B)}(A \ot B)
\geq \nu_{p,m_p(A)}(A)\nu_{p,m_p(B)}(B)
= \nu_{p,\infty}(A)\nu_{p,\infty}(B)
= \nu_{p,\infty}(A \ot B).
\]
This proves the assertion.
\end{proof}

The following classes attain the completely bounded norm at the first level.

\begin{prop}
\label{prop-level-one}
Let $A \in \M_n(\Cbb)$ be a symbol satisfying one of the following conditions.
\begin{enumerate}
\item There exist vectors $\xi_1,\ldots,\xi_n,\eta_1,\ldots,\eta_n$ in a finite-dimensional Hilbert space $K$ such that $a_{ij} = \langle \xi_j,\eta_i\rangle$ for all $i,j$ and $\max_j\norm{\xi_j}\max_i\norm{\eta_i} = \max_{i,j}|a_{ij}|$. This holds in particular if $A$ is positive semidefinite, or if $A$ has rank one.
\item There is an integer $1 \leq k \leq n$ such that the last $n-k$ columns of $A$ vanish, the first $k$ columns have entries of modulus one, and there is a probability vector $q \in \R^n$ with $\sum_{i=1}^n q_i\overline{a_{ib}}a_{ic} = \delta_{bc}$ for $1 \leq b,c \leq k$. This holds in particular if $A$ is a complex Hadamard matrix, with $k = n$ and $q_i = \frac{1}{n}$.
\end{enumerate}
Then $m_p(A) = 1$. Moreover, in case 1 we have $\nu_{p,m}(A) = \max_{i,j}|a_{ij}|$, and in case 2 we have $\nu_{p,m}(A) = k^{|\frac{1}{2}-\frac{1}{p}|}$, for any $m \geq 1$.
\end{prop}

\begin{proof}
By \eqref{eq-duality} and Proposition~\ref{prop-endpoints}, it suffices to consider $2 < p < \infty$. In both cases, we prove $\nu_{p,1}(A) \geq \nu_{\infty,1}(A)^{1-\frac{2}{p}}(\max_{i,j}|a_{ij}|)^{\frac{2}{p}}$, so that Lemma~\ref{lem-interpolation} gives $\nu_{p,\infty}(A) \leq \nu_{p,1}(A)$.

1. Let $V,V' \co \Cbb^n \to \Cbb^n \ot K$ be the linear maps defined by $Ve_j = e_j \ot \xi_j$ and $V'e_i = e_i \ot \eta_i$. For any $x \in \M_n$ and any $j$, we have
\[
V'^*(x \ot \I_K)Ve_j
= V'^*\Bigl(\sum_{i=1}^n x_{ij}e_i \ot \xi_j\Bigr)
= \sum_{i=1}^n x_{ij}\langle \xi_j,\eta_i\rangle e_i
= M_A(x)e_j.
\]
Since $\norm{V} = \max_j\norm{\xi_j}$ and $\norm{V'} = \max_i\norm{\eta_i}$, we obtain $\nu_{\infty,1}(A) \leq \max_{i,j}|a_{ij}|$. Testing on matrix units gives $\nu_{q,1}(A) \geq \max_{i,j}|a_{ij}|$ for any $q$. Thus $\nu_{\infty,1}(A) = \max_{i,j}|a_{ij}|$, and Lemma~\ref{lem-interpolation} gives $\nu_{p,m}(A) \leq \max_{i,j}|a_{ij}| \leq \nu_{p,1}(A)$ for any $m$. If $A$ is positive semidefinite, it is the Gram matrix $a_{ij} = \langle \xi_j,\xi_i\rangle$ of vectors $\xi_1,\ldots,\xi_n$, and the Cauchy--Schwarz inequality gives $|a_{ij}| \leq \max_l a_{ll} = \max_l\norm{\xi_l}^2$, with equality for a diagonal entry. If $a_{ij} = \beta_j\overline{\gamma_i}$ has rank one, we take $K = \Cbb$, $\xi_j = \beta_j$ and $\eta_i = \gamma_i$.

2. For any $x \in \M_n$, the matrix $M_A(x)$ is supported in the first $k$ columns, where $A$ has entries of modulus one. Denoting by $P_k$ the orthogonal projection onto the span of $e_1,\ldots,e_k$, we obtain
\[
\norm{M_A(x)}_\infty
\leq \norm{M_A(x)}_2
= \norm{xP_k}_2
\leq \sqrt{k}\norm{xP_k}_\infty
\leq \sqrt{k}\norm{x}_\infty,
\]
since $xP_k$ has rank at most $k$. Thus $\nu_{\infty,1}(A) \leq \sqrt{k}$, and Lemma~\ref{lem-interpolation} gives $\nu_{p,\infty}(A) \leq k^{\frac{1}{2}-\frac{1}{p}}$. Now, consider the matrix $x$ defined by $x_{ib} = \sqrt{q_i}\overline{a_{ib}}$ for $b \leq k$ and $x_{ib} = 0$ for $b > k$. For $b,c \leq k$, we have $(x^*x)_{bc} = \sum_i q_ia_{ib}\overline{a_{ic}} = \delta_{bc}$, so that $x$ has exactly $k$ nonzero singular values, all equal to $1$, and $\norm{x}_p = k^{\frac{1}{p}}$. On the other hand, $M_A(x)_{ib} = \sqrt{q_i}$ for $b \leq k$, so that $M_A(x)$ is the rank one matrix $\sqrt{q}\mathbf{1}_k^{\mathsf T}$, where $\sqrt q = (\sqrt{q_i})_i$ and $\mathbf{1}_k \in \Cbb^n$ is the indicator vector of the first $k$ coordinates. Its norm is $\norm{\sqrt q}_2\norm{\mathbf{1}_k}_2 = \sqrt{k}$. We conclude that $\nu_{p,1}(A) \geq k^{\frac{1}{2}-\frac{1}{p}} \geq \nu_{\infty,1}(A)^{1-\frac{2}{p}}(\max_{i,j}|a_{ij}|)^{\frac{2}{p}}$, since $\nu_{\infty,1}(A) \leq \sqrt{k}$ and $\max_{i,j}|a_{ij}| = 1$. For a complex Hadamard matrix $H$, the identity $H^*H = n\I_n$ gives the condition with $q_i = \frac{1}{n}$.
\end{proof}

\begin{remark}\normalfont
\label{rem-two-by-two}
For $p = 4$, the preprint \cite[Theorem 3.2, p.~8]{Arh2026}, which has not yet been refereed, states that $\norm{M_C}_{\cb,S_2^4 \to S_2^4} = \norm{M_C}_{S_2^4 \to S_2^4}$ for any $C \in \M_2$, that is, $m_4(C) = 1$. By \eqref{eq-duality}, this statement is equivalent to $m_{4/3}(C) = 1$ for any $C \in \M_2$.
\end{remark}

By Proposition~\ref{prop-attainment-stability}, finite direct sums and tensor products of the symbols of Proposition~\ref{prop-level-one}, and, if \cite[Theorem 3.2, p.~8]{Arh2026} holds, of those of Remark~\ref{rem-two-by-two} when $p \in \{\frac{4}{3},4\}$, again have a finite attainment level, bounded by the product of the levels of the tensor factors. The next proposition describes the attainment level as a function of the symbol.

\begin{prop}
\label{prop-attainment-level}
Fix $n \geq 1$.
\begin{enumerate}
\item For any $m \geq 1$, the set $\mathcal A_m \ov{\mathrm{def}}{=} \{A \in \M_n(\Cbb) : m_p(A) \leq m\}$ is closed. In other words, $m_p$ is lower semicontinuous.
\item The function $m_p$ is bounded on $\M_n(\Cbb)$ if and only if every $A \in \M_n(\Cbb)$ admits a neighborhood on which $m_p$ is bounded.
\item Suppose that $m_p(A) < \infty$ for any $A$ in a nonempty open subset $U$ of $\M_n(\Cbb)$. Then the set of points of $U$ admitting a neighborhood on which $m_p$ is bounded is open and dense in $U$.
\end{enumerate}
\end{prop}

\begin{proof}
1. Recall from the proof of Proposition~\ref{prop-approx} that $|\nu_{p,m}(A)-\nu_{p,m}(B)| \leq \sum_{i,j}|a_{ij}-b_{ij}|$ for any $m \in \{1,2,\ldots\} \cup \{\infty\}$. Thus $\nu_{p,m}$ and $\nu_{p,\infty}$ are continuous, and $\mathcal A_m = \{A : \nu_{p,m}(A) = \nu_{p,\infty}(A)\}$ is closed.

2. If $m_p$ is bounded on $\M_n(\Cbb)$, it is bounded on every neighborhood of every point. Conversely, suppose that $m_p$ is locally bounded. The set $\Sigma = \{A : \sum_{i,j}|a_{ij}| = 1\}$ is compact, hence is covered by finitely many open sets on which $m_p$ is bounded. Thus $m_p$ is bounded on $\Sigma$, hence on $\M_n(\Cbb) \setminus \{0\}$ by homogeneity, and $m_p(0) = 1$.

3. Let $G$ be the set of points of $U$ admitting a neighborhood on which $m_p$ is bounded. It is open by definition. Let $V \subset U$ be a nonempty open set. By assumption, we have $V = \bigcup_{m \geq 1}(\mathcal A_m \cap V)$, and each $\mathcal A_m \cap V$ is closed in $V$ by 1. Since $V$ is an open subset of a finite-dimensional space, it is a Baire space. Hence some $\mathcal A_m \cap V$ has nonempty interior $O$ in $V$. We have $m_p \leq m$ on $O$, so that $O \subset G \cap V$. Thus $G$ meets every nonempty open subset of $U$.
\end{proof}

Consequently, if Question~\ref{quest-attainment} has a positive answer for a pair $(n,p)$, then the set of symbols at which $m_p$ is not locally bounded is a closed nowhere dense cone, and Question~\ref{quest-universal} asks whether this cone is empty. Conversely, if there is a nonempty open set $U$ such that $m_p$ is unbounded on every nonempty open subset of $U$, then each $\mathcal A_m \cap U$ is nowhere dense in $U$, and the Baire category theorem shows that $m_p(A) = \infty$ for a dense $G_\delta$ subset of symbols $A \in U$.

We finally give a criterion for a strict increase at the next level. It involves only data at a fixed level. For $A \in \M_n(\Cbb)$, $m \geq 1$ and $1 \leq i,j \leq n$, we put
\begin{equation}
\label{eq-Dj-Ei}
D_j \ov{\mathrm{def}}{=} \diag(a_{1j},\ldots,a_{nj}) \ot \I_m,
\quad
E_i \ov{\mathrm{def}}{=} \diag(a_{i1},\ldots,a_{in}) \ot \I_m.
\end{equation}
For a matrix $X$, we write $|X| = (X^*X)^{\frac{1}{2}}$ and $|X^*| = (XX^*)^{\frac{1}{2}}$, and for $p > 2$ the powers $|X|^{p-2}$ and $|X^*|^{p-2}$ are defined by functional calculus with the convention $0^{p-2} = 0$.

\begin{prop}
\label{prop-second-order}
Let $2 < p < \infty$, $A \in \M_n(\Cbb)$ and $m \geq 1$. Let $X \in \M_{nm}$ be nonzero, put $Y = M_A^{(m)}(X)$ and $\rho = \frac{\norm{Y}_p^p}{\norm{X}_p^p}$. Suppose that there exist $1 \leq j \leq n$ and $v \in \Cbb^n \ot \Cbb^m$ such that
\begin{equation}
\label{eq-second-order-column}
\big\langle |Y^*|^{p-2}D_jv,D_jv\big\rangle
> \rho\big\langle |X^*|^{p-2}v,v\big\rangle,
\end{equation}
or that there exist $1 \leq i \leq n$ and $w \in \Cbb^n \ot \Cbb^m$ such that
\begin{equation}
\label{eq-second-order-row}
\big\langle |Y|^{p-2}E_i^*w,E_i^*w\big\rangle
> \rho\big\langle |X|^{p-2}w,w\big\rangle.
\end{equation}
Then $\nu_{p,m+1}(A)^p > \rho$.
\end{prop}

\begin{proof}
We first suppose that \eqref{eq-second-order-column} holds. We identify $\Cbb^m$ with the span of the first $m$ vectors of the canonical basis of $\Cbb^{m+1}$, and we denote by $\iota \co \Cbb^n \ot \Cbb^m \to \Cbb^n \ot \Cbb^{m+1}$ the corresponding isometry. Put $X_0 = \iota X\iota^*$ and $f = e_j \ot e_{m+1}$. For $\epsi > 0$, we consider
\[
X_\epsi
\ov{\mathrm{def}}{=} X_0+\epsi(\iota v)f^*,
\quad
Y_\epsi
\ov{\mathrm{def}}{=} M_A^{(m+1)}(X_\epsi).
\]
The matrix $X_0$ is the zero padding of $X$, so that $M_A^{(m+1)}(X_0) = \iota Y\iota^*$. The matrix $(\iota v)f^*$ has a single nonzero column, with column index $(j,m+1)$, whose entry with row index $(l,\alpha)$ is the corresponding coordinate of $v$. Since the multiplier multiplies this entry by $a_{lj}$, we have $M_A^{(m+1)}((\iota v)f^*) = (\iota D_jv)f^*$. Since $\iota^*f = 0$, we have $X_0f = 0$ and $(\iota Y\iota^*)f = 0$. Expanding the products, we obtain
\[
X_\epsi X_\epsi^*
= \iota\bigl(XX^*+\epsi^2vv^*\bigr)\iota^*,
\quad
Y_\epsi Y_\epsi^*
= \iota\bigl(YY^*+\epsi^2(D_jv)(D_jv)^*\bigr)\iota^*.
\]
Since $\iota$ is an isometry, it follows that
\[
\norm{X_\epsi}_p^p
= \Tr\bigl((XX^*+\epsi^2vv^*)^{\frac{p}{2}}\bigr),
\quad
\norm{Y_\epsi}_p^p
= \Tr\bigl((YY^*+\epsi^2(D_jv)(D_jv)^*)^{\frac{p}{2}}\bigr).
\]
The function $g(s) = |s|^{\frac{p}{2}}$ is continuously differentiable on $\R$, since $\frac{p}{2} > 1$, and $g'(s) = \frac{p}{2}\sgn(s)|s|^{\frac{p}{2}-1}$. As explained after \eqref{eq-log-derivative}, for selfadjoint matrices $P,Q$ the function $s \mapsto \Tr g(P+sQ)$ is differentiable at $0$, with derivative $\Tr(g'(P)Q)$. For a positive matrix $P = XX^*$, we have $g'(P) = \frac{p}{2}|X^*|^{p-2}$. Applying this with $s = \epsi^2$, we obtain
\[
\norm{X_\epsi}_p^p
= \norm{X}_p^p+\frac{p}{2}\epsi^2\alpha+o(\epsi^2),
\quad
\norm{Y_\epsi}_p^p
= \norm{Y}_p^p+\frac{p}{2}\epsi^2\beta+o(\epsi^2),
\]
where $\alpha \ov{\mathrm{def}}{=} \langle |X^*|^{p-2}v,v\rangle$ and $\beta \ov{\mathrm{def}}{=} \langle |Y^*|^{p-2}D_jv,D_jv\rangle$. Since $\norm{Y}_p^p = \rho\norm{X}_p^p$, we deduce
\[
\norm{Y_\epsi}_p^p-\rho\norm{X_\epsi}_p^p
= \frac{p}{2}\epsi^2(\beta-\rho\alpha)+o(\epsi^2),
\]
which is positive for sufficiently small $\epsi > 0$ by \eqref{eq-second-order-column}. For such $\epsi$, we have $\nu_{p,m+1}(A)^p \geq \frac{\norm{Y_\epsi}_p^p}{\norm{X_\epsi}_p^p} > \rho$.

Now, suppose that \eqref{eq-second-order-row} holds. Observe that $M_{A^*}^{(m)}(X^*) = (M_A^{(m)}(X))^* = Y^*$, where $A^*$ is the adjoint matrix, and that $\nu_{p,m}(A^*) = \nu_{p,m}(A)$ for any $m$, since taking adjoints is an isometry of every Schatten class. The matrix associated with $A^*$ by the first formula of \eqref{eq-Dj-Ei} with index $i$ is $\diag(\overline{a_{i1}},\ldots,\overline{a_{in}}) \ot \I_m = E_i^*$. Thus \eqref{eq-second-order-row} is \eqref{eq-second-order-column} for the triple $(A^*,X^*,Y^*)$, whose quotient is again $\rho$. The first part gives $\nu_{p,m+1}(A)^p = \nu_{p,m+1}(A^*)^p > \rho$.
\end{proof}

At a maximizing matrix, Proposition~\ref{prop-second-order} gives necessary conditions for attainment.

\begin{cor}
\label{cor-second-order}
Let $2 < p < \infty$, $A \in \M_n(\Cbb)$ and $m \geq 1$, and suppose that $\nu_{p,m+1}(A) = \nu_{p,m}(A)$. This holds in particular if $m \geq m_p(A)$. Let $X \in \M_{nm}$ be a nonzero matrix such that $\norm{M_A^{(m)}(X)}_p = \nu_{p,m}(A)\norm{X}_p$, and put $Y = M_A^{(m)}(X)$. Then, for any $1 \leq i,j \leq n$, we have the inequalities
\begin{equation}
\label{eq-necessary}
D_j^*|Y^*|^{p-2}D_j
\leq \nu_{p,m}(A)^p|X^*|^{p-2},
\quad
E_i|Y|^{p-2}E_i^*
\leq \nu_{p,m}(A)^p|X|^{p-2}.
\end{equation}
In particular, we have $D_j(\ker X^*) \subset \ker Y^*$ and $E_i^*(\ker X) \subset \ker Y$.
\end{cor}

\begin{proof}
The inequalities \eqref{eq-necessary} are the negations of \eqref{eq-second-order-column} and \eqref{eq-second-order-row} for all vectors, with $\rho = \nu_{p,m}(A)^p$, and Proposition~\ref{prop-second-order} shows that \eqref{eq-second-order-column} and \eqref{eq-second-order-row} cannot hold since $\nu_{p,m+1}(A)^p = \rho$. If $v \in \ker X^*$, then $|X^*|^{p-2}v = 0$, so that the first inequality of \eqref{eq-necessary} gives $\norm{|Y^*|^{\frac{p-2}{2}}D_jv}^2 \leq 0$. Since $|Y^*|^{\frac{p-2}{2}}$ and $Y^*$ have the same kernel, we obtain $D_jv \in \ker Y^*$. The second inclusion is proved in the same way.
\end{proof}

\begin{remark}\normalfont
\label{rem-second-order}
If $1 < p < 2$, we have $m_p(A) = m_{p'}(A)$ by \eqref{eq-duality}, so that Corollary~\ref{cor-second-order} applies to the maximizing matrices of the problem with exponent $p' > 2$. The kernel conditions are not vacuous for symbols with vanishing columns or rows. Indeed, suppose that $A \neq 0$ and that the last $n-k$ columns of $A$ vanish, with $k < n$. Maximizing matrices exist at every level by compactness. If $X$ is a maximizing matrix at level $m$, then so is the matrix obtained by replacing by zero the columns of $X$ indexed by $(j,\beta)$ with $j > k$, since this does not change $Y$ and does not increase $\norm{X}_p$. The latter matrix has rank at most $km < nm$, so that its adjoint has a nonzero kernel. For this truncated maximizing matrix $X'$ and $Y' = M_A^{(m)}(X') = Y$, Corollary~\ref{cor-second-order} requires $D_j(\ker X'^*) \subset \ker Y'^*$ for all $j$ as soon as $\nu_{p,m+1}(A) = \nu_{p,m}(A)$.

On the other hand, the conditions of Corollary~\ref{cor-second-order} are only necessary, and part of them holds at any maximizing matrix. Indeed, let $p > 2$, suppose that $A \neq 0$ and let $X$ be a nonzero maximizing matrix at level $m$, with $Y = M_A^{(m)}(X)$ and $\rho = \nu_{p,m}(A)^p$. Recall that $Y|Y|^{p-2} = |Y^*|^{p-2}Y$, and denote by $e_{(j,\beta)} = e_j \ot e_\beta$ the vectors of the canonical basis of $\Cbb^n \ot \Cbb^m$. Differentiating $\norm{Y+\epsi M_A^{(m)}(Z)}_p^p-\rho\norm{X+\epsi Z}_p^p \leq 0$ at $\epsi = 0$ by means of \eqref{eq-log-derivative}, for any $Z \in \M_{nm}$, gives $M_{\overline{A}}^{(m)}(|Y^*|^{p-2}Y) = \rho|X^*|^{p-2}X$. Comparing the columns with index $(j,\beta)$ of both sides and using $Ye_{(j,\beta)} = D_jXe_{(j,\beta)}$, we obtain $D_j^*|Y^*|^{p-2}D_jv = \rho|X^*|^{p-2}v$ for $v = Xe_{(j,\beta)}$. Thus the first inequality of \eqref{eq-necessary} is an equality on the span of the columns of $X$ with indices $(j,\beta)$, $1 \leq \beta \leq m$, and Proposition~\ref{prop-second-order} can only detect a strict increase through other directions.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\subsection{A uniform bound for the norm ratios of the construction}

The existence of a strict increase at a large level does not by itself control its relative size. For our family, a uniform estimate holds for every real parameter.

\begin{prop}
\label{prop-ratio}
Let $r \geq 4$ be even, $k = r(r-1)$, $1 < p < \infty$, and $\alpha_p = |\frac{1}{2}-\frac{1}{p}|$. For any $t \in \R$, we have
\begin{equation}
\label{eq-ratio}
\frac{\nu_{p,\infty}(A^{(r)}(t))}{\nu_{p,1}(A^{(r)}(t))}
\leq \min\left\{1+\left(\frac{2}{k}\right)^{\alpha_p}|t|,\ 1+2^{\alpha_p}\right\}.
\end{equation}
For the real family in Corollary~\ref{cor-real}, the same estimate holds with $q$ in place of $k$.
\end{prop}

\begin{proof}
Write $A^{(r)}(t) = A_0+t\Xi$, where $A_0  \ov{\mathrm{def}}{=}  H_k \ot J_2$ and $\Xi  \ov{\mathrm{def}}{=}  (H_k \circ C) \ot R_2$. Every column of $H_k \circ C$ has exactly two nonzero entries of modulus one. The entries of $\Xi$ admit a Hilbert-space factorization with row vectors of norm one and column vectors of norm $\sqrt{2}$: the row vector corresponding to $(a,x)$ is $xe_a$, and the column vector corresponding to $(b,y)$ is $\zeta_{(b,y)} = y\sum_{l=1}^k h_{lb}c_{lb}e_l$, so that the $((a,x),(b,y))$ entry of $\Xi$ is $\langle \zeta_{(b,y)},xe_a\rangle$ for the inner product linear in the first variable. The associated Schur map on an operator-norm matrix algebra is of the form $X \mapsto U^*(X \ot \I_k)V$, with $\norm U \leq 1$ and $\norm V \leq \sqrt{2}$. The same factorization at every amplification level gives $\nu_{\infty,m}(\Xi) \leq \sqrt{2}$.

Duality gives $\nu_{1,m}(\Xi) \leq \sqrt{2}$, and $\nu_{2,m}(\Xi) = 1$. Interpolating these bounds on the finite Schatten classes as in Lemma~\ref{lem-interpolation}, with constants independent of $m$, yields
\begin{equation}
\label{eq-D-bound}
1 \leq \nu_{p,1}(\Xi) \leq \nu_{p,\infty}(\Xi) \leq 2^{\alpha_p}.
\end{equation}
For example, if $p > 2$, interpolation between $2$ and $\infty$ has parameter $1-\frac{2}{p}$, giving $(\sqrt{2})^{1-\frac{2}{p}} = 2^{\alpha_p}$. Use duality below $2$. The lower bound follows by testing a matrix unit. Lemma~\ref{lem-fourier-normers}, duality and the Hilbert--Schmidt case give $\nu_{p,\infty}(A_0) = \nu_{p,1}(A_0) = k^{\alpha_p}$. Thus
\begin{equation}
\label{eq-ratio-upper}
\nu_{p,\infty}(A^{(r)}(t)) \leq k^{\alpha_p}+2^{\alpha_p}|t|.
\end{equation}

Permuting the two rows $(a,+1),(a,-1)$ for every $a$ changes $A^{(r)}(t)$ into $A^{(r)}(-t)$. Row permutations of symbols preserve every Schatten multiplier norm, since the corresponding input and output row permutations are isometries. Consequently, $t \mapsto \nu_{p,1}(A^{(r)}(t))$ is even. Since $A^{(r)}(t)+A^{(r)}(-t) = 2A_0$ and $A^{(r)}(t)-A^{(r)}(-t) = 2t\Xi$, the triangle inequality and this evenness give
\begin{align*}
2\nu_{p,1}(A_0) &\leq \nu_{p,1}(A^{(r)}(t))+\nu_{p,1}(A^{(r)}(-t)) = 2\nu_{p,1}(A^{(r)}(t)),\\
2|t|\nu_{p,1}(\Xi) &\leq \nu_{p,1}(A^{(r)}(t))+\nu_{p,1}(A^{(r)}(-t)) = 2\nu_{p,1}(A^{(r)}(t)).
\end{align*}
Since $\nu_{p,1}(A_0) = k^{\alpha_p}$ and $\nu_{p,1}(\Xi) \geq 1$ by \eqref{eq-D-bound}, we obtain $\nu_{p,1}(A^{(r)}(t)) \geq k^{\alpha_p}$ and $\nu_{p,1}(A^{(r)}(t)) \geq |t|$.
Hence the ratio in \eqref{eq-ratio} is at most $(k^{\alpha_p}+2^{\alpha_p}|t|)/\nu_{p,1}(A^{(r)}(t))$ by \eqref{eq-ratio-upper}. Bounding the denominator below by $k^{\alpha_p}$ gives the first bound $1+(\frac{2}{k})^{\alpha_p}|t|$. Since $\nu_{p,1}(A^{(r)}(t)) \geq \max\{k^{\alpha_p},|t|\}$, we have $k^{\alpha_p} \leq \nu_{p,1}(A^{(r)}(t))$ and $2^{\alpha_p}|t| \leq 2^{\alpha_p}\nu_{p,1}(A^{(r)}(t))$, which gives the second bound $1+2^{\alpha_p}$. The proof for the real family is unchanged: its nonzero perturbation columns still have two nonzero entries of modulus one, and its base norm is $q^{\alpha_p}$.
\end{proof}

\begin{remark}\normalfont
\label{rem-direct-sum}
For a fixed $1 < p < \infty$, the existence of a bounded Schur multiplier on $S^p$ which is not completely bounded is equivalent to unboundedness, over finite symbols, of the ratios $\frac{\nu_{p,\infty}(A)}{\nu_{p,1}(A)}$. Indeed, if these ratios are unbounded, choose finite symbols $A_j$ with $\nu_{p,1}(A_j) = 1$ and $\nu_{p,\infty}(A_j) \geq j$. The symbol with diagonal blocks $A_j$ and zero off-diagonal blocks defines a multiplier of norm one: first apply the contractive block-diagonal pinching, then use the $\ell^p$ sum of the block norms. Its completely bounded norm is infinite by compression to each block. Conversely, a uniform bound for the finite ratios passes to every finite amplification of an infinite bounded Schur multiplier, by compressing to finite corners and using the density of finite matrices in $S^p$. Proposition~\ref{prop-ratio} therefore rules out obtaining such an example by taking a direct sum solely of members of the two families constructed here.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Open questions}
\label{sec-questions}

Fix $1 < p < \infty$ with $p \neq 2$. The results above separate exact finite attainment, approximation and first-order growth. We formulate the following questions with these distinctions in mind.

\begin{quest}
\label{quest-attainment}
For every $n \geq 1$ and every $A \in \M_n(\Cbb)$, does there exist a finite integer $m(A,p)$ such that $\nu_{p,m(A,p)}(A) = \nu_{p,\infty}(A)$?
\end{quest}

Smith's lemma answers the corresponding question for maps with an operator-norm matrix target, and Proposition~\ref{prop-endpoints} gives level one at $p = 1,2,\infty$. At intermediate exponents, Theorem~\ref{thm-main} gives only a lower bound on a possible attainment level for particular symbols. Even Proposition~\ref{prop-derivative-attainment} does not settle this question for $A_{H,B}(t)$: higher-order terms may favor larger ancillary spaces. An analysis of the next terms at the Clifford norming matrices is a possible approach, but it would have to control competitors outside those matrices as well. By Lemma~\ref{lem-levelwise}, the question asks whether the completely bounded norm of $M_A \co S_n^p \to S_n^p$ is attained at a finite matrix level in the usual sense. Section~\ref{sec-attainment} gives a positive answer for the symbols of Proposition~\ref{prop-level-one}, for those of Remark~\ref{rem-two-by-two} when $p \in \{\frac{4}{3},4\}$ provided that \cite[Theorem 3.2, p.~8]{Arh2026} holds, and for their direct sums and tensor products, and Corollary~\ref{cor-second-order} gives necessary conditions on the maximizing matrices at an attaining level. Finite dimensionality of the data does not by itself force finite attainment in related optimization problems: for the quantum XOR games of Regev and Vidick indexed by $n \geq 2$, the perfect winning probability is only achieved in the limit of infinite entanglement \cite[Theorem 1.2, p.~5]{RV2012}.

\begin{quest}
\label{quest-universal}
For every fixed pair $(n,p)$, does there exist a finite integer $N(n,p)$ such that $\nu_{p,N(n,p)}(A) = \nu_{p,\infty}(A)$ for every $A \in \M_n(\Cbb)$?
\end{quest}

This assertion is stronger than Question~\ref{quest-attainment}. Compactness proves its approximate version in Proposition~\ref{prop-approx}. It does not prove exact attainment: the sets where equality holds are closed, and an increasing closed cover of a compact set need not admit a finite subcover. Any exact bound, if it exists, must satisfy \eqref{eq-large-N}. In particular, arguments based only on the finite dimension of the symbol space would have to produce more than a polynomial bound. In the notation of Section~\ref{sec-attainment}, the question asks whether $m_p$ is bounded on $\M_n(\Cbb)$, and Proposition~\ref{prop-attainment-level} shows that this holds if and only if $m_p$ is locally bounded. Consider a family $A(t)$ with $A(0) \neq 0$, for which all base norms $\nu_{p,m}(A(0))$, $m \geq 1$, coincide and all right derivatives $f_m'(0+)$ of $f_m(t) = \log\nu_{p,m}(A(t))$ exist. Since $f_m \leq f_{m'}$ for $m \leq m'$ and all $f_m(0)$ coincide, the sequence $(f_m'(0+))_m$ is nondecreasing. If its supremum were not attained, then for any $m$ there would be $m' > m$ with $f_{m'}'(0+) > f_m'(0+)$. Since $f_{m'}(0) = f_m(0)$, this gives $f_{m'}(t) > f_m(t)$, hence $m_p(A(t)) > m$, for all $0 < t < t_m$, for some $t_m > 0$ depending on $m$. The question would then have a negative answer for this size. By Proposition~\ref{prop-derivative-attainment} for $p > 2$, and by \eqref{eq-duality} for $1 < p < 2$, this cannot happen within the class \eqref{eq-general-perturbation}. For more general real perturbations of the symbols $H \ot J_\ell$, the companion note \cite{AGnote} gives a sufficient condition for a negative answer, in terms of a weighted bilinear optimization over positive operator valued measures. We do not know whether this condition is ever satisfied.

\begin{quest}
\label{quest-growth}
Can one construct symbols $A_j \in \M_{n_j}(\Cbb)$ with $\nu_{p,m_j}(A_j) > \nu_{p,m_j-1}(A_j)$ and
$\frac{\log(m_j)}{\sqrt{n_j}} \to \infty$? What upper bounds on exact detection levels are possible under additional assumptions on the symbols?
\end{quest}

Our construction gives $\log(m_*)$ of order $\sqrt n$. Proposition~\ref{prop-derivative-attainment} shows that this order cannot be improved by a first-order obstruction within \eqref{eq-general-perturbation}, since every real coefficient matrix of order $k$ attains its maximal derivative by level $\exp(O(\sqrt{k}))$. Improving the order would therefore require, for instance, another base symbol, a different norming geometry, an obstruction involving higher-order terms, or a first-order obstruction for real perturbations of $H \ot J_\ell$ outside the class \eqref{eq-general-perturbation}, for instance with $\ell = 2$ and marginal terms, to which Proposition~\ref{prop-derivative-attainment} does not apply, see \cite{AGnote}. Corollary~\ref{cor-real} already gives real symmetric symbols at the same order. These restrictions do not remove the phenomenon. Reducing the constants in their symbol size remains a more specific direction.

\begin{samepage}
\begin{quest}
\label{quest-quantitative}
For $p > 2$ and even $r \geq 6$, can one give a positive explicit lower bound for
\[
\Delta_{p,r} \ov{\mathrm{def}}{=} \frac{\sqrt{2}}{r(r-1)}
- \left.\frac{\d}{\d t}\right|_{t=0+}\log\nu_{p,2^{\frac{r}{2}-1}-1}(A^{(r)}(t)),
\]
and use it to obtain an explicit $t_0(p,r)$ and a lower bound on the relative norm separation for $0 < t < t_0(p,r)$?
\end{quest}
\end{samepage}

For $r = 4$, Proposition~\ref{prop-r4-derivatives} gives $\Delta_{p,4} = \frac{3\sqrt2-\sqrt3(1+\sqrt2)}{36}$. For general even $r$, the proof gives $\Delta_{p,r} > 0$ by compactness. Even for $r = 4$, an explicit perturbation radius requires a uniform remainder estimate. Approximate intertwining of near-optimal CHSH$(r)$ strategies with the canonical optimal one, as in \cite[Theorem 6]{Ostrev2015}, and dimension bounds for approximate XOR strategies \cite{OV2018} suggest a quantitative approach. The weighted inner product creates an additional difficulty: small eigenvalues of $T$ make unweighted matrix estimates inappropriate. One must combine a weighted stability estimate with a controlled loss of spectral mass. A modulus for the remainder in the Schatten norm expansion would then have to be uniform on the relevant unit sphere. Duality transfers any resulting estimate to $1 < p < 2$.

\begin{quest}
\label{quest-approx}
Let $N_p(n,\epsi)$ be the least integer satisfying \eqref{eq-approx} for all symbols of size $n$. What upper and lower bounds on $N_p(n,\epsi)$ can be obtained in terms of $n$, $p$ and $0 < \epsi < 1$?
\end{quest}

For each particular symbol in Theorem~\ref{thm-main}, define $\eta  \ov{\mathrm{def}}{=}  1-\frac{\nu_{p,m_*-1}(A)}{\nu_{p,m_*}(A)} > 0$. Then $N_p(2r(r-1),\epsi) \geq m_*$ for every $0 < \epsi < \eta$: otherwise monotonicity and \eqref{eq-approx} would give $\nu_{p,m_*-1}(A) \geq (1-\epsi)\nu_{p,\infty}(A) \geq (1-\epsi)\nu_{p,m_*}(A)$, a contradiction. This is a precise qualitative consequence, but it does not prescribe the admissible accuracy as a function of $p,r$. Question~\ref{quest-quantitative} is needed for that purpose. Moreover, \eqref{eq-ratio} implies that level one already gives relative accuracy at least $\bigl(1+(2/k)^{\alpha_p}|t|\bigr)^{-1}$ for this family. Large exact detection levels can therefore coexist with good low-level approximation.

\begin{quest}
\label{quest-noncb}
Can a modification of the perturbation construction, or a controlled operation on its symbols, produce finite Schur multipliers with $\frac{\nu_{p,\infty}(A)}{\nu_{p,1}(A)}$ arbitrarily large?
\end{quest}

This is the finite-dimensional form of the bounded versus completely bounded problem described in Remark~\ref{rem-direct-sum} and \cite[Section 1]{CW2019}. The unmodified family cannot do so by Proposition~\ref{prop-ratio}, regardless of the choice of $r$ and $t$. One possible direction is to combine several obstructions in tensor products. Such a construction would require estimates for the ordinary multiplier norm of the tensor product: a separation at one finite level does not make the ordinary norm multiplicative. Another direction is to choose a base multiplier whose norming matrices encode a Bell expression with a growing value ratio. The variational formula \eqref{eq-variational} transfers dimension obstructions, but does not itself supply the necessary growth of norm ratios.

\paragraph{AI statement}
AI tools were used for mathematical exploration, checking arguments, literature searches, language editing and LaTeX preparation during the development of this version.

{\footnotesize

\vspace{0.2cm}

\noindent C\'edric Arhancet\\
\noindent 6 rue Didier Daurat, 81000 Albi, France\\
URL: \href{http://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
cedric.arhancet@protonmail.com\\%cedric.arhancet@gmail.com
ORCID: 0000-0002-5179-6972

\vspace{0.2cm}

\noindent  Adri\'an M. Gonz\'alez-P\'erez \\
Universidad Aut\'onoma de Madrid \\
URL: \href{https://sites.google.com/site/adrgzlper}{https://sites.google.com/site/adrgzlper}\\
adrian.gonzalez@uam.es\\
ORCID: 0000-0002-8880-5780

}


\small
\begin{thebibliography}{99}

\bibitem[AG-n]{AGnote}
C. Arhancet and A. M. Gonz\'alez-P\'erez.
\newblock First-order growth and uniform attainment levels for Schur multipliers.
\newblock Companion note, manuscript, version v07.

\bibitem[Arh26]{Arh2026}
C. Arhancet.
\newblock Optimal square size for separating the operator and completely bounded norms of Schur multipliers on $S^4$.
\newblock Preprint, \href{https://arxiv.org/abs/2609.29643v1}{arXiv:2609.29643v1}, 3 September 2026.

\bibitem[CW19]{CW2019}
M. Caspers and G. Wildschut.
\newblock On the complete bounds of $L_p$-Schur multipliers.
\newblock Arch. Math. (Basel) 113 (2019), no. 2, 189--200.
\newblock \href{https://doi.org/10.1007/s00013-019-01316-7}{doi:10.1007/s00013-019-01316-7}.

\bibitem[HST26a]{HST2026}
J. Huang, F. Sukochev and A. Tomskova.
\newblock Schur multipliers with unequal operator and completely bounded norms on $S_p$, $1 < p \neq 2 < \infty$.
\newblock Preprint, \href{https://arxiv.org/abs/2608.20933v3}{arXiv:2608.20933v3}, 14 September 2026.


\bibitem[HST26b]{HST2026b}
J. Huang, F. Sukochev and A. Tomskova.
\newblock Boundedness of a Schur multiplier on the Schatten $p$-class, $1<p \not= 2< \infty$, does not imply complete boundedness
\newblock Preprint, \href{https://arxiv.org/abs/2611.22111}{arXiv:2611.22111}, 23 November 2026.

\bibitem[Ost16]{Ostrev2015}
D. Ostrev.
\newblock The structure of nearly-optimal quantum strategies for the non-local XOR games.
\newblock Quantum Inf. Comput. 16 (2016), nos. 13--14, 1191--1211.
\newblock Preprint version: The structure of optimal and nearly-optimal quantum strategies for non-local XOR games, \href{https://arxiv.org/abs/1506.00607v1}{arXiv:1506.00607v1}, 2015. Section and theorem numbers refer to this version.

\bibitem[OV18]{OV2018}
D. Ostrev and T. Vidick.
\newblock Entanglement of approximate quantum strategies in XOR games.
\newblock Quantum Inf. Comput. 18 (2018), nos. 7--8, 617--631.
\newblock \href{https://arxiv.org/abs/1609.01652}{arXiv:1609.01652}.

\bibitem[Pis98]{Pisier1998}
G. Pisier.
\newblock Non-commutative vector valued $L_p$-spaces and completely $p$-summing maps.
\newblock Ast\'erisque 247 (1998), vi+131 pp.

\bibitem[Pis03]{Pisier2003}
G. Pisier.
\newblock Introduction to Operator Space Theory.
\newblock London Mathematical Society Lecture Note Series 294. Cambridge University Press, Cambridge, 2003.

\bibitem[RV15]{RV2012}
O. Regev and T. Vidick.
\newblock Quantum XOR games.
\newblock ACM Trans. Comput. Theory 7 (2015), no. 4, Art. 15, 43 pp.
\newblock \href{https://doi.org/10.1145/2799560}{doi:10.1145/2799560}. Theorem and page numbers refer to \href{https://arxiv.org/abs/1207.4939v1}{arXiv:1207.4939v1}.

\bibitem[Slo11]{Slofstra2011}
W. Slofstra.
\newblock Lower bounds on the entanglement needed to play XOR non-local games.
\newblock J. Math. Phys. 52 (2011), no. 10, 102202.
\newblock \href{https://doi.org/10.1063/1.3652924}{doi:10.1063/1.3652924}. Section and theorem numbers refer to \href{https://arxiv.org/abs/1007.2248v2}{arXiv:1007.2248v2}.

\bibitem[Smi83]{Smith1983}
R. R. Smith.
\newblock Completely bounded maps between $C^*$-algebras.
\newblock J. London Math. Soc. (2) 27 (1983), no. 1, 157--166.
\newblock \href{https://doi.org/10.1112/jlms/s2-27.1.157}{doi:10.1112/jlms/s2-27.1.157}.

\end{thebibliography}
\end{document}